\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=26mm,bottom=27mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath,microtype,fancyhdr,enumitem,xcolor,needspace,booktabs,array,longtable}
\usepackage{tikz}
\definecolor{navy}{HTML}{173C50}
\definecolor{teal}{HTML}{08665F}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Circulation on shrinking cylinders in axisymmetric Navier--Stokes flow},pdfauthor={Rishad Shahmurov}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand*{\l@section}{\@dottedtocline{1}{0em}{1.8em}}\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\dm}{\,dm}
\newcommand{\dt}{\,dt}
\newcommand{\dl}{\,d\lambda}
\newcommand{\dn}{\,d\mu}
\newcommand{\dv}{\,dV}
\newcommand{\B}{\mathcal B}
\newcommand{\LL}{\mathcal L}
\newcommand{\M}{\mathcal M}
\newcommand{\F}{\mathcal F}
\newcommand{\PP}{\mathcal P}
\newcommand{\J}{\mathcal J}
\newcommand{\I}{\mathcal I}
\newcommand{\D}{\mathcal D}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Z}{\mathcal Z}
\newcommand{\av}[1]{\overline{#1}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\err}{\mathcal O_{\log}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\para}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\step}[2]{\par\smallskip\noindent\textbf{Step #1} (\textit{#2}).\enspace}
\newcommand{\idea}{\par\smallskip\noindent\textit{Idea of the proof.}\enspace}

\newcommand{\Af}{\mathsf A}
\newcommand{\DA}{\mathsf D_{\mathsf A}}
\newcommand{\Tr}{\mathsf T}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy} Circulation on shrinking cylinders\\[3pt]
in axisymmetric Navier--Stokes flow\par}
\vspace{12pt}
{\large Rishad Shahmurov\textsuperscript{$*$}\par}
\vspace{6pt}
{\small Cellular Products Research and Development,
595 East Crossville Road, Roswell, GA 30075, USA\par}
\vspace{5pt}
{\small 23 December 2026}
\end{center}
{\renewcommand{\thefootnote}{}\footnotetext{\textsuperscript{$*$}Corresponding
author. E-mail: \href{mailto:rshahmurov@crimson.ua.edu}{rshahmurov@crimson.ua.edu}.}}
\begin{abstract}
We prove a regularity criterion for the three-dimensional axisymmetric
Navier--Stokes equations with swirl. It suffices that the circulation decay
like $(\log(1/r))^{-3/4}$ with any finite coefficient, uniformly in
height and time along a sequence of radii tending to zero. This
improves the pointwise logarithmic powers $3/2$ of Wei and $5/4$ of
Palasek. We average along the axis at a length determined by the
radius and track the interaction of two vorticity components as
successively larger amplitudes are included. The same estimate gives
a global regularity criterion in terms of the initial circulation
and the $\dot H^{1/2}$ norm of the initial velocity. Further criteria
use axial velocity or energy loss. With a small enough circulation bound near the
axis one can use velocity increments on the axis alone.
\end{abstract}

\noindent\textbf{Keywords:} axisymmetric Navier--Stokes equations;
swirl; circulation; axial velocity; regularity criteria.

\noindent\textbf{2020 Mathematics Subject Classification:} 35Q30, 76D05,
35B65, 35K55.

{\small\setcounter{tocdepth}{1}\tableofcontents}

\section{Introduction and statements}\label{sec:intro}
\subsection{How much circulation can reach the axis?}
Let $u$ be the strong solution of
\[
  u_t+u\cdot\nabla u+\nabla p=\nu\Delta u,\qquad
  \nabla\cdot u=0 \quad\text{in }\R^3,\qquad \nu>0,
\]
with smooth, rapidly decreasing, divergence-free, axisymmetric data.
We allow swirl. Assume $u$ is regular on $[0,T)$, with $T<\infty$.
\emph{Continuation} means smooth extension past $T$.
The circulation $2\pi r u^\theta$ around a horizontal circle centered
on the axis tends to zero as $r\downarrow0$ at each regular time.
We ask how slow this decay may be, uniformly up to time $T$, if the
solution is to continue.

It is convenient to remove the physical units. Fix $0\le a<T$ and $r_0>0$,
measure length, time and velocity in the units $r_0$, $r_0^2/\nu$ and
$\nu/r_0$, and restart the clock at time $a$. In these normalized variables
$a=0$, $\nu=r_0=1$, and $T$ denotes the remaining time. We use cylindrical
coordinates $(r,\theta,z)$ and write
\[
  x=\log(1/r),\qquad w=u^\theta,\qquad \Gamma=rw,\qquad V=u^z .
\]
In physical units the normalized circulation is $ru^\theta/\nu$.
The maximum principle bounds $|\Gamma|$ by $\|\Gamma(0)\|_\infty$.
This bound is unchanged by Navier--Stokes scaling. Whether it suffices
for regularity is open. To measure additional decay we write $H_\alpha$,
$\alpha>0$, for the condition
\[
 |\Gamma(r,z,t)|\le A x^{-\alpha}\qquad\text{for } x\ge x_0,\ z\in\R,\
 0\le t<T,
\]
with some finite constant $A$. Because the starting time $a$ is arbitrary,
it is enough that such an estimate holds at late times.

At logarithmic distance $S$ from the axis measure the largest circulation
on just the cylindrical surface $r=e^{-S}$. Write
\[
 b(S)=\sup_{z\in\R,\,0\le t<T}|\Gamma(e^{-S},z,t)|.
\]
Our first theorem gives a lower bound for this supremum on \emph{every}
sufficiently small cylinder at a singularity. Thus it suffices to
control $b$ along a single sequence of radii.
\begin{theorem}\label{th:main}
There is an absolute $c>0$ such that the solution continues if
\begin{equation}\label{eq:main}
 \liminf_{S\to\infty}\left(\frac S{\log S}\right)^{3/4} b(S)<c .
\end{equation}
In particular $H_\alpha$ suffices for every $\alpha\ge3/4$, with no
smallness restriction on $A$.
\end{theorem}
For example, under $H_{3/4}$ the expression in \eqref{eq:main} is at
most $A/(\log S)^{3/4}$. The radii in the theorem can be arbitrarily
far apart. At each chosen radius the supremum includes all heights and
all times in the stated interval.

\para{Why one surface suffices}
The proof works on the band $\B=\{S\le x\le2S\}$. If $m(S)$ is the
supremum of $|\Gamma|$ there over the same heights and times, then
\[
 b(S)\le m(S)\le\max\{b(S),\,e^{-2S}\|u^\theta(0)/r\|_\infty\}.
\]
Indeed, apply comparison to both signs of $\Gamma$ inside the outer
cylinder. Its value on the axis is zero and the second term bounds its
initial values inside. One can first work on each closed regular time
interval and then let its endpoint tend to $T$. Thus \eqref{eq:main}
is equivalent to the band criterion used below. The same comparison
applies to the interior bound in \cite[Theorem~1.2]{Pal}. The gain
here is in the amount of circulation allowed at a given radius.

\subsection{Where the power $3/4$ comes from}
The logarithmic criteria of Lei and Zhang \cite{LZ}, Wei \cite{Wei}
and Palasek \cite{Pal} reach the powers $2$, $3/2$ and $5/4$,
respectively. Smaller powers allow slower decay. To see which estimate
must change, consider the pair of vorticities used in
\cite{CFZ,LZ,Wei,Pal},
\[
 J=\omega^r/r,\qquad G=\omega^\theta/r .
\]

\para{A loop with two factors of $\Gamma$}
The two quantities feed each other through the radial strain $U=u^r/r$.
\[
 J\ \xrightarrow{\ \ \Gamma\ \ }\ G\
 \xrightarrow{\ \Delta_5U=\partial_zG\ }\ \nabla U\
 \xrightarrow{\ \ \Gamma\ \ }\ J .
\]
A swirl that varies with height gives $J\ne0$, and the source $-2\Gamma J/r^2$
then produces $G$. The function $G$ determines the strain through an elliptic
equation. A strain that varies in space distorts the swirl and changes $J$. The
source in this step is the divergence of a field of size
$|u^\theta\nabla U|=|\Gamma\nabla U|/r$. Going around the loop once we meet
$\Gamma$ twice. If $|\Gamma|\le\varepsilon$ near the axis, this gives a factor
$\varepsilon^2$, multiplied by a loss that depends on the estimates used. The
solution continues if the product is small.

The loss comes from the number of scales. In the $G$ energy identity the
interaction is
\[
 -4\int\Gamma JG\,\frac{dr}{r}\dd z\dt .
\]
The measure $dr/r$ gives the same weight to every doubling of the radius, and
neither $J$ nor $G$ has to vanish at the axis. So all scales can contribute.

\para{What the two steps cost}
Following the comparison in \cite[\S1.3]{Pal}, suppose the circulation
has size $\varepsilon$ over $S$ logarithmic scales. The two middle columns
below give the size of the interaction in the $G$ equation and of the
stretching in the $J$ equation, up to constants. Their product must be small.
The last two rows are the results of this paper. Their proofs do not separate
the two factors in this way, and we explain them below.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
 & $G$ equation & $J$ equation & Product\\
\midrule
Wei & $\varepsilon S^2$ & $\varepsilon S$ & $\varepsilon^2 S^3$\\
Palasek & $\varepsilon S^2$ & $\varepsilon\sqrt S$ & $\varepsilon^2 S^{5/2}$\\
Corollary~\ref{cor:one} & \multicolumn{2}{c}{axial averages of $J$} & $\varepsilon^2S^2$\\
Theorem~\ref{th:main} & \multicolumn{2}{c}{integration over amplitudes} & $\varepsilon^2(S/\log S)^{3/2}$\\
\bottomrule
\end{tabular}
\end{center}
Wei cuts off the radial Hardy estimate at the vortex core. Palasek
integrates in height first and uses a trace estimate uniform in radius.
Zhou \cite{Zhou} obtains a related gain for the squared swirl.
Even removing every power of $S$ from the stretching estimate would
leave $\varepsilon^2 S^2$ in this argument. Palasek points out that
to pass below exponent one the estimate of the first interaction
itself must change.

\para{Keeping the two factors together}
We first test the $J$ equation with an axial average of $J$. In a
uniform radial contraction, incompressibility stretches vertical
lengths in proportion to $r^{-2}$. Choosing the averaging length this
way cancels that part of the transport. This already gives the power
one with a small coefficient (Corollary~\ref{cor:one}).

For the further gain, truncate $G$ at amplitude $e^s$ and ask how
the signed integral above changes as $s$ increases. The main observation is
that the radial strain seen at one level can be estimated by an
\emph{integral over lower levels}, up to a small shift.
Weighting the levels exponentially then gives a factor $q^{-1}$
from one integration and $q^{-1/2}$ from another under a square root.
The resulting coefficient is
\[
 \varepsilon^2 S^{3/2}q^{-3/2},\qquad q=(\log S)/100 .
\]
Along the sequence in \eqref{eq:main} this coefficient is small. Sections~\ref{sec:clip}--\ref{sec:close}
explain why we can integrate over the levels and why $q$ can have this size.

The power $3/4$ also occurs in \cite[Remark~1.4]{Pal}, with an
additional mean-square condition. For the model profile $b(x)=Ax^{-3/4}$
the quantity $S^{3/2}\int_S^{2S}b(x)^2\dd x$ grows like $A^2 S$.
Theorem~\ref{th:main} needs no bound on that quantity. Chang's
criterion \cite{Chang} instead controls an annular mean square at
fixed height and time. Its order of averaging and taking suprema is
different, so the comparison of powers here concerns pointwise bounds.

\para{Two meanings of circulation}
Here $\Gamma$ measures swirl around a circle. The Whitney criterion
\cite{Whitney} measures $\int_Q|\omega^\theta|\,dr\,dz$ on cells
in the meridional plane. A pure swirl has zero cell mass at that
instant and can have large $\Gamma$. A meridional field without
swirl gives the reverse example. The two tests use different
measurements of a solution. Earlier work estimates the signed
work of the generated vorticity \cite{History} and the inward
displacement on sliding time intervals \cite{Compression}. In this
paper the interaction is estimated directly from $\Gamma$ on the
selected scales.

\subsection{What can be measured through axial velocity?}
There are two ways to use axial velocity. Its values away from the
axis can force decay of $\Gamma$ by transport and diffusion. Its
increments on the axis measure the inward motion directly, since
$\partial_z V(0,z,t)=-2\lim_{r\to0}u^r/r$.

The next theorem uses the values away from the axis. It allows $r|V|$ to grow
like a small multiple of $\sqrt{\log\log(1/r)}$ and assumes no decay of $\Gamma$.
\begin{theorem}\label{th:stream}
Let $\ell(s)=\log\log(e^e+1/s)$ and
$\mathcal A(r,z,t)=r^{-1}\int_0^r yV(y,z,t)\dd y$.
For an absolute $c_1>0$, each of the following inequalities implies continuation.
\begin{equation}\label{eq:stream}
 \limsup_{r\downarrow0}\frac{\sup_{z\in\R,\,0\le t<T}r|V(r,z,t)|}{\sqrt{\ell(r)}}<c_1,
 \qquad
 \limsup_{t\uparrow T}\frac{\|\mathcal A(t)\|_\infty}{\sqrt{\ell(T-t)}}<c_1 .
\end{equation}
\end{theorem}
Here $\mathcal A$ is the mean of $yV(y,z,t)$ over $0<y<r$.
Incompressibility gives $u^r=-\mathcal A_z$ and $V=\mathcal A_r+\mathcal A/r$,
so the cutoff terms in a local circulation estimate can be written
using $\mathcal A$ alone. This is why one component is enough here, in
the oscillation method of \cite{Pan,CTZ}.

For measurements on the axis, consider first a centered interval
of half-length $l$ and allow its length to depend on the observation
point. For $\lambda=\lambda(r)>0$ put
\[
 C_\lambda(r,z,t)=\inf_{0\le l\le \lambda r}
 \frac{V(0,z+l,t)-V(0,z-l,t)}{4l},
\]
with the limiting value $\partial_zV(0,z,t)/2$ at $l=0$. Thus each
quotient is the average of the inward strain $-u^r/r$ on that
interval, evaluated at the axis.

Under $H_\alpha$ it suffices that at each point \emph{one} of these quotients
is not too large. The interval may be long compared with $r$.

\begin{theorem}\label{th:two}
Assume $H_\alpha$ for some $\alpha>0$ and $A>0$. Fix $0<\kappa<\sqrt{18}$
and put $\lambda(r)=\kappa x^{2\alpha}/A^2$. Suppose that for $0<r<R$,
$z\in\R$ and $t_0\le t<T$,
\begin{equation}\label{eq:diffcond}
\begin{gathered}
 C_{\lambda(r)}(r,z,t)\le q_0/r^2+b_0(t),\qquad
 0\le q_0<\tfrac12-\kappa/\sqrt{72},\\
 \liminf_{t\uparrow T}\frac1{\ell(t)}\int_{t_0}^t(b_0)_+\dd s<\frac14,
 \qquad \ell(t)=\log\frac{T-t_0}{T-t}.
\end{gathered}
\end{equation}
Then the solution continues.
\end{theorem}
At $\alpha=2/3$ this allows half-lengths up to $\kappa r x^{4/3}/A^2$.
One admissible interval at each point suffices. The time error may be
integrable or as large as $\beta/(T-t)$ with $\beta<1/4$. The case
$H_{2/3}$ alone remains open.

A second test uses the largest net increase on the axis. It requires
only a fixed circulation bound near the axis. For $1\le q\le\infty$ let
\[
 J_q(t)=\sup_{z_1<z_2}
 \frac{\bigl(V(0,z_2,t)-V(0,z_1,t)\bigr)_+}{(z_2-z_1)^{1-1/q}} .
\]
Thus $J_1$ is the largest net increase of $V$ along the axis, and $J_\infty$ is
the supremum of the positive part of $\partial_zV(0,\cdot,t)$. Under the
local circulation bound below, it suffices that $J_q$ is integrable in time
to the power that makes the condition scale invariant.
\begin{theorem}\label{th:axis}
Let $|\Gamma|\le m$ for $0<r<R$ and $t_0\le t<T$, where $0<m<\sqrt3$. Let
$1\le q\le\infty$ and let $s$ be given by $\frac2s+\frac1q=2$. If
\begin{equation}\label{eq:axisserrin}
 \int_{t_0}^TJ_q(t)^s\dt<\infty ,
\end{equation}
then the solution continues. More precisely, if continuation fails, there are
$c=c(m,q)>0$ and a constant $C$ depending on the solution such that for all
$t_0\le t<T$
\begin{equation}\label{eq:axislower}
 \int_{t_0}^tJ_q(t')^s\dd t'
 \ \ge\ c\,\log\frac{T-t_0}{T-t}-C .
\end{equation}
For $q=\infty$ one may take $c=\frac12$, and $m=\sqrt3$ is allowed.
\end{theorem}
By H\"older's inequality $J_q\le\|(\partial_zV(0,\cdot,t))_+\|_{L^q(\R)}$.
For $q=1$ an oscillating function may have large total positive
variation and small net increases. In comparison with criteria
involving a component or a derivative throughout space \cite{CT,CFZ},
the observation here is confined to one line and requires a cap on
circulation. Corollary~\ref{cor:axis} gives explicit constants for short
intervals and Corollary~\ref{cor:vort} quantifies the effect of a small cap.

\subsection{Energy loss and a condition on the initial data}
Let $E(t)=\|u(t)\|_{L^2(\R^3)}^2$ and $E(T)=\lim_{t\uparrow T}E(t)$.
The energy equality gives
\begin{equation}\label{eq:clock}
 \Theta(t):=\frac{E(t)-E(T)}{2\sqrt{T-t}}
 =\frac1{\sqrt{T-t}}\int_t^T\|\nabla u(t')\|_{L^2(\R^3)}^2\dd t' .
\end{equation}
For $\frac12\le s\le1$ put
\begin{equation}\label{eq:sobolev}
 \mathcal N_s(t)=(T-t)^{s-1/2}\,\|u(t)\|_{\dot H^s(\R^3)}^2 .
\end{equation}
Thus $\mathcal N_1$ is the enstrophy multiplied by $\sqrt{T-t}$, and
$\mathcal N_{1/2}$ is the square of the critical norm $\|u(t)\|_{\dot H^{1/2}}$. All
these numbers are invariant under scaling. We compare them with the largest
circulation in the last parabolic neighborhood of the axis,
\[
 \Gamma_{\max}(t)=\sup\{|\Gamma(r,z,t')|:\ r\le\sqrt{T-t},\ z\in\R,\
 t\le t'<T\},
\]
through the decreasing function
\[
 \Phi(m)=m^{-4/3}\log(e+1/m)\quad(m>0),\qquad\Phi(0)=+\infty .
\]
The next theorem says that at a singularity both $\Theta$ and $\mathcal N_s$ tend
to infinity, and that they are exponentially large if the circulation is small.
\begin{theorem}\label{th:clock}
Suppose that continuation fails at $T$. Then $\Theta(t)\to\infty$ and
$\mathcal N_s(t)\to\infty$ as $t\uparrow T$, for every $\frac12\le s\le1$. Moreover,
for every $0\le t<T$,
\begin{equation}\label{eq:price}
 \log\bigl(2+\min\{\Theta(t),\mathcal N_s(t)\}\bigr)\ \ge\
 c\,\Phi\bigl(\Gamma_{\max}(t)\bigr),
\end{equation}
where $c>0$ depends only on an upper bound for $\|\Gamma(0)\|_\infty$.
\end{theorem}
So the solution continues if one of these numbers stays bounded along one
sequence $t_j\uparrow T$, and the bound may be as large as we like. Conversely
all of them stay bounded at a regular time. For $s=1$ the theorem says that the
enstrophy exceeds every fixed multiple of $(T-t)^{-1/2}$, the rate in Leray's
lower bound. For $s=1/2$ the divergence is known for general flows \cite{Ser2},
and \eqref{eq:price} relates its size to the remaining circulation. Two related
results concern the energy. Farwig, Kozono and Sohr \cite{FKS} work in bounded
domains and assume a small one-sided H\"older constant. Seregin \cite{Ser} excludes
axisymmetric singularities at which the scale-invariant energies stay bounded.

The case $s=\frac12$ is special, because $\mathcal N_{1/2}(0)$ does not depend on
$T$. At $t=0$ it turns \eqref{eq:price} into a condition on the initial data.
\begin{theorem}\label{th:data}
There is an absolute constant $C$ with the following property. If, in units with
$\nu=1$,
\begin{equation}\label{eq:data}
 \Phi\bigl(\|\Gamma(0)\|_\infty\bigr)\ \ge\
 C\,\log\bigl(2+\|u(0)\|_{\dot H^{1/2}(\R^3)}\bigr),
\end{equation}
then the solution is smooth for all time.
\end{theorem}
For large $N=\|u(0)\|_{\dot H^{1/2}}$ it suffices to have
$\|\Gamma(0)\|_\infty\le c(\log\log N/\log N)^{3/4}$.
The data conditions of Wei \cite[Remark~1.1]{Wei} and Palasek
\cite[Remark~1.3]{Pal} involve a scale-invariant product of energy
and weighted vorticity norms. Palasek raises the question of a condition that
contains only critical norms, and Theorem~\ref{th:data} is of this type. Liu
\cite{Liu} proved global existence for data in certain critical spaces when the
swirl part is sufficiently small. In Theorem~\ref{th:data} only the circulation
has to be small, and the dependence on the critical norm is explicit.
Section~\ref{sec:data-examples} separates this test from the two earlier
data conditions of Wei and Palasek.

\subsection{A guide to the proofs}
On a first reading one can stop at Corollary~\ref{cor:one}, which is short and
already gives every power above one, and then read the calculation at the start
of Section~\ref{sec:close}. That calculation shows which two estimates are needed
from Sections~\ref{sec:clip} and~\ref{sec:transfer}. The numerical choices made
there are collected in Table~\ref{tab:param}. Section~\ref{sec:diff}, on the axis,
can be read directly after Section~\ref{sec:prefix}. The result on initial data uses
the quantitative bound of Proposition~\ref{prop:quant}.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Sections needed & Main tool\\
\midrule
Corollary~\ref{cor:one} (powers $>1$) & \ref{sec:prefix}, \ref{sec:J} & Gaussian test for $J$\\
Theorem~\ref{th:main} (power $3/4$) & \ref{sec:prefix}--\ref{sec:close} & truncation levels, two slopes\\
Theorem~\ref{th:stream} (axial velocity) & \ref{sec:prefix}, \ref{sec:J}, \ref{sec:drift} & local oscillation decay\\
Theorem~\ref{th:two} (axial differences) & \ref{sec:prefix}, \ref{sec:diff} & weighted radial moment\\
Theorem~\ref{th:axis} (increments on the axis) & \ref{sec:prefix}, \ref{sec:diff} & growth of the energy\\
Theorems~\ref{th:clock}, \ref{th:data} & \ref{sec:prefix}--\ref{sec:drift}, \ref{sec:clock} & restarting on a shorter interval\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Notation}
The following table lists the symbols used across several sections.
Local parameters are defined where they first enter.
\begin{center}\small
\begin{longtable}{@{}>{$}l<{$}p{0.70\textwidth}@{}}
\toprule
\text{Symbol} & Meaning\\
\midrule
x=\log(1/r) & logarithmic distance to the axis\\
w=u^\theta,\ \Gamma=rw,\ V=u^z & swirl, circulation, axial velocity\\
U=u^r/r,\ F=w/r & radial velocity and swirl divided by radius\\
G=\omega^\theta/r,\ J=\omega^r/r=-F_z & vorticity components divided by radius\\
Z=\Gamma J & the source in the $G$ equation, $\LL G=-2Z/r^2$\\
Y=w(U_z,-U_r) & the divergence source in the $J$ equation\\
B,\ \Delta_j,\ \LL & transport $rU\partial_r+V\partial_z$; the radial Laplacian in $j$ dimensions; $\LL=\partial_t+B-\Delta_5$\\
dm,\ dV,\ d\lambda & $r\,dr\,dz$; $dm\,dt$; $r^{-2}dV=dx\,dz\,dt$\\
D(f) & Dirichlet form $\|\nabla f\|_2^2+\|f(0,\cdot)\|_{2,z}^2$\\
N(t),\ W,\ t_* & enstrophy-type record of $G$, its level $e^{5S}$, first hitting time (Lemma~\ref{lem:record})\\
\B,\ m(S) & band $S\le x\le2S$; supremum of $|\Gamma|$ on the band\\
\varepsilon,\ M & an upper bound for $m(S)$; $M=\varepsilon\sqrt{SW}$\\
\rho,\ \beta,\ d\mu & $r^2+e^{-8S}$; $r^2/\rho$; $\beta\,d\lambda$\\
P_h,\ Q_h & axial Gaussian smoothing of width $h$; $Q_h=-h\partial_hP_h$\\
\M & maximal function in the axial variable\\
L,\ A & $\log S$; $\max(1,S^{3/4}m(S))$ from Section~\ref{sec:clip} on\\
\Tr,\ \Tr_K,\ f_K & truncation function, truncation at level $K=e^s$, and $\partial_s\Tr_K$ (Section~\ref{sec:clip})\\
\av{a} & weighted average over the width parameter $b\in[b_-,b_+]$\\
\err(S^{-a}) & a quantity bounded by $C_*L^CS^{-a}$\\
U_0(z),\ \ell(t) & trace of $U$ on the axis; $\log((T-t_0)/(T-t))$ (Section~\ref{sec:diff})\\
J_q(t),\ \mu(t) & one-sided increments of $V$ on the axis; circulation cap in $r<(T-t)^{3/8}$ (Section~\ref{sec:diff})\\
\Theta(t),\ \mathcal N_s(t) & scaled energy loss before $T$; scaled Sobolev norm (Section~\ref{sec:clock})\\
\Gamma_{\max}(t),\ \Phi & circulation cap in $r\le\sqrt{T-t}$; the function $m^{-4/3}\log(e+1/m)$ (Section~\ref{sec:clock})\\
C & a numerical constant, which may change from line to line\\
C_* & a constant that depends only on $\max(1,\|\Gamma(0)\|_\infty)$ in Sections~\ref{sec:prefix}--\ref{sec:close} and may depend on the solution in Sections~\ref{sec:drift}--\ref{sec:clock}\\
\bottomrule
\end{longtable}\addtocounter{table}{-1}
\end{center}
\renewcommand{\theHtable}{choices.\arabic{table}}
The increment $J_q$ carries a subscript, while $J$ is a vorticity
component. The parameter $s$ is a truncation level in
Sections~\ref{sec:clip}--\ref{sec:close} and an exponent in the norm criteria.
In Section~\ref{sec:diff}, $\lambda(r)$ sets an interval length
and $d\lambda$ still denotes logarithmic measure.

\section{Equations on a regular time interval}\label{sec:prefix}
We work on regular time intervals. The choice of their starting
time will matter when we use the same estimate again near $T$.

\subsection{Variables and equations}
Use the notation
\[
 U=u^r/r,\quad F=w/r,\quad J=-F_z,\quad G=(\partial_z u^r-\partial_r V)/r,
 \quad Z=\Gamma J=-\frac{\partial_z(\Gamma^2)}{2r^2}.
\]
Set $B=rU\partial_r+V\partial_z$, $\Delta_j=\partial_{rr}+(j-2)r^{-1}
\partial_r+\partial_{zz}$, and $\LL=\partial_t+B-\Delta_5$. We suppress
the angular factor $2\pi$. Write
\[
 dm=r\dd r\dd z,\qquad dV=dm\dt,\qquad
 d\lambda=r^{-2}dV=dx\dd z\dt
\]
with positive orientation. Bare spatial $L^2$ norms use $dm$. The symbol $dV$ denotes the space-time measure, while $V$ without a differential is the axial velocity.
In these variables the equations are
\begin{align}
 V_z&=-2U-rU_r,\qquad \Delta_5 U=G_z,\qquad
 (\partial_t+B-\Delta_1)\Gamma=0, \label{eq:kin}\\
 \LL F&=-2UF,\quad \LL G=-2FJ=-2Z/r^2,\quad
 \LL J=\operatorname{div}_m Y,\quad Y=w(U_z,-U_r).
 \label{eq:pde}
\end{align}
Here $\operatorname{div}_m Y=r^{-1}\partial_r(rY^r)+\partial_z Y^z$.
For instance, differentiating the $F$ equation gives
$(2F+rF_r)U_z-rU_r F_z$ in the $J$ equation.
Parity gives $u^r,w=O(r)$ on smooth slices and zero radial derivatives
of the even quotients at the axis. Comparison gives
$\|\Gamma(t)\|_\infty\le g=\|\Gamma(0)\|_\infty$.
Besides the circulation bound and the length of the interval, we
will need only the physical dissipation and the initial second derivatives. Set
\begin{equation}\label{eq:Kdata}
 \mathcal K=2+T+\|\nabla^2 u(0)\|_{L^2(\R^3)}^2
                  +\int_0^T\|\nabla u\|_{L^2(\R^3)}^2\dt,\qquad M_0=\max(1,g).
\end{equation}
Here and below Cartesian derivatives of $u$ use full space norms.
We will use
\begin{equation}\label{eq:kinetic}
 \int\big[F^2+U^2+r^2(J^2+G^2+|\nabla U|^2)\big]\dv
 +\|G(0)\|_2^2+\|J(0)\|_2^2\le C\mathcal K .
\end{equation}
Indeed angular differentiation of $u$ controls $F,U$ and
$rU_r=\partial_ru^r-U$. Angular differentiation of the vorticity
controls $J,G$ pointwise by $|\nabla\omega|$, giving the initial terms.
We first integrate with spatial cutoffs on closed regular intervals.
The Sobolev bounds there and \eqref{eq:kinetic} allow us to remove
the cutoffs. This also applies after a restart, where we use no
rapid decay assumption on the new initial slice.

\subsection{The five-dimensional elliptic problem}
The radial velocity is recovered from $G$ through the elliptic equation
$\Delta_5U=G_z$ in \eqref{eq:kin}. Here $\Delta_5$ is the Laplacian of
$\R^5$ acting on functions that depend only on the distance $r$ to an axis
and on $z$. We record the energy identities for this equation.

Write $D(f)=\|\nabla f\|_2^2+\|f(0,\cdot)\|_{2,z}^2$.
Integration in $r$ gives $-(f,\Delta_5 f)_m=D(f)$.
Test the elliptic equation by $U$, and its height derivative by $U_z$.
Integrating the right side in height and using Cauchy--Schwarz gives
\begin{equation}\label{eq:ell}
 D(U)\le\|G\|_2^2,\qquad D(U_z)\le\|G_z\|_2^2 .
\end{equation}

We need both an interior estimate and a trace estimate on the axis.
One expansion gives both. For a smooth decaying $f$ even in $r$, put
$L_a f=f_{rr}+a f_r/r+f_{zz}$. Then
\begin{equation}\label{eq:square}
 \|L_a f\|_2^2=\|f_{rr}\|_2^2+a^2\|f_r/r\|_2^2+\|f_{zz}\|_2^2
 +2\|f_{rz}\|_2^2+(a-1)\|f_z(0,\cdot)\|_{2,z}^2 .
\end{equation}
Indeed the $f_{rr}f_r$ cross term vanishes by parity and decay.
Integrating the other two cross terms first in height and then in
radius leaves $2\|f_{rz}\|_2^2+2(1-a)\int f_{rz} f_z\dd r\dd z$.
This proves the formula. For $a=3$ all terms are nonnegative and
$L_3U=G_z$. Changing $3$ to $-3$ preserves every interior square.
Subtracting the two identities will isolate the trace in
Section~\ref{sec:diff}.

We also need a bound at each fixed radius,
\begin{equation}\label{eq:trace}
 \sup_{r>0}\|\nabla U(r,\cdot)\|_{2,z}^2\le C\|G_z\|_2^2 .
\end{equation}
To see this, integrate the radial derivative of the squared line norm to
infinity and move a height derivative in the $U_z U_{rz}$ term. The bound
is $2(\|U_{rr}\|_2+\|U_{zz}\|_2)\|U_r/r\|_2$.

\subsection{Choosing the stopping time}
We choose the size of the vorticity energy so that its source must
come from the prescribed band. Throughout Sections~\ref{sec:prefix}--\ref{sec:close}
take
\[
 S\ge\max\{S_0(M_0),100\log\mathcal K\},\qquad W=e^{5S}.
\]
Here $C$ denotes a numerical constant, $C_*$ may depend only on $M_0$,
and the threshold $S_0(M_0)$ can increase finitely many times.
In particular $\mathcal K\le e^{S/100}$. The reason for the number
five will be clear just below the lemma.
\begin{lemma}\label{lem:record}
If continuation fails, the continuous function
\[
 N(t)=1+\|G(t)\|_2^2+2\int_0^t D(G)\dd t'
\]
is unbounded. At its first hit $t_*$ of $W$ one has
\begin{equation}\label{eq:record}
 W-N(0)=-4\int ZG\dl,\qquad
 \gamma(r,t):=\sup_z|\Gamma(r,z,t)|
 \le C_*\min\{1,(W^{1/3}r)^{3/2}\}\qquad(t\le t_*).
\end{equation}
Unless specified otherwise all space-time integrals in the band proof
end at $t_*$.
\end{lemma}
The first hit exists since $N(0)\le1+C\mathcal K<W/2$.
The level $e^{5S}$ is chosen for two comparisons. Outside $x=S$ the squared
logarithmic norms cost at most $C\mathcal K e^{4S}$ by \eqref{eq:kinetic}.
Inside $x=2S$ we want $W^{1/3}e^{-2S}$ small. Thus any fixed exponent
strictly between $4.01$ and $6$ works for these two comparisons.
The choice $5$ leaves room on both sides.
\begin{proof}
\step{1}{the identity}
Multiply the $G$ equation in \eqref{eq:pde} by $G$ and integrate in $dV$. The
transport term vanishes by incompressibility, the diffusion gives $D(G)$, and
the source gives $-2\int ZG\,r^{-2}dV=-2\int ZG\dl$. Multiplying by two gives
the identity in \eqref{eq:record}.

\step{2}{bounded $N$ implies continuation}
Three-dimensional Fourier
splitting at frequency $\|\nabla^2 U\|_2/\|\nabla U\|_2$ gives
$\|U\|_\infty^2\lesssim\|\nabla U\|_2\|\nabla^2 U\|_2$,
where the Cartesian Hessian includes $U_r/r$. If $N$ stays bounded then
$U\in L^4_tL^\infty$, and the equation
$(\partial_t+B-\Delta_3+r^{-2})w=-Uw$ bounds $w$ by comparison.
Testing
\[
 (\partial_t+B-\Delta_3+r^{-2})(rG)=U(rG)+\partial_z(wF)
\]
by $rG$ now bounds $\|rG\|_2$ by Gronwall and \eqref{eq:kinetic}.
The meridional field is divergence free with curl $rG e_\theta$,
hence bounded in $H^1$. Interpolation for $w$ gives $u\in L^\infty_t L^6$.
Testing the original system by $-\Delta u$ gives
$\frac{d}{dt}\|\nabla u\|_2^2\le C\|u\|_6^4\|\nabla u\|_2^2$
by interpolation of $\|\nabla u\|_3$. Local strong existence in $H^1$
then extends the solution.

\step{3}{small circulation near the axis}
A single comparison will also work when we restart with only
second derivatives bounded. Let
\[
 \beta_0'=1-2\|U\|_\infty\beta_0,\qquad \beta_0(0)=\mathcal K^{-1},
 \qquad P=1-\exp\bigl(-r^2/(4\beta_0)\bigr).
\]
The circulation operator applied to $P$ has the sign of
$1-\beta_0'+2U\beta_0\ge0$. Since $v\mapsto v^{3/4}$ is increasing
and concave, $P^{3/4}$ is also a supersolution. At time zero, by
Morrey's inequality and $\|\nabla u\|_6\le C\|\nabla^2u\|_2$,
\[
 |\Gamma(r,z,0)|\le\min\{M_0,C\sqrt{\mathcal K}\,r^{3/2}\}
 \le C_* P(r,0)^{3/4}.
\]
Indeed the azimuthal component of the velocity vanishes at the axis.
Comparison applies to both signs, for instance by first using
$(P+\delta)^{3/4}$ and sending $\delta$ to zero.

By the estimate in Step~2, $\int_0^{t_*}\|U\|_\infty^4\dt\le CW^2$.
On a segment of length at most $W^{-2/3}$, H\"older therefore bounds
$\int\|U\|_\infty\dt$ by an absolute constant. In the integrating factor
formula for $\beta_0$ keep the final segment of that length, or the
initial term if the time is shorter. Since $\mathcal K^{-1}\ge W^{-2/3}$,
we have $\beta_0\gtrsim W^{-2/3}$. This proves \eqref{eq:record}.
If $\|F(0)\|_\infty$ is available, comparison with $P$ itself gives
the stronger quadratic dependence on $r$, with a constant also
depending on that norm.
\end{proof}

\section{A Gaussian test for the radial vorticity}\label{sec:J}
At the stopping time the signed work has size $W$.
To see what is missing from the ordinary energy estimate, let
$\varepsilon$ bound the circulation on $\B=\{S\le x\le2S\}$.
A radial integration will give $\|G\|_{L^2(\B,d\lambda)}\lesssim S\sqrt W$.
We need a better estimate on the other factor, $Z=\Gamma J$.
The averaging in this section gains a factor $\sqrt S$ in the norm of
$J$ compared with the same radial integration.

We allow any upper bound
$\varepsilon\ge m(S)$ with $S^{-5/4}\le\varepsilon\le1$, and put
$M=\varepsilon\sqrt{SW}$. We shall use
\[
 \rho=r^2+e^{-8S},\qquad \beta=r^2/\rho,\qquad d\mu=\beta\dl=dV/\rho .
\]
The regularization keeps each smoothing width finite on the axis.
On the band $\beta$ is exponentially close to one. Beyond $x=4S$ it
decays exponentially, which allows integration up to the axis.

The first lemma controls everything off the band. Outside the band the
energy bound \eqref{eq:kinetic} (far from the axis) or the small circulation
of Lemma~\ref{lem:record} (close to the axis) makes all contributions
negligible. It also gives the basic size of $Y$ and $J$.
\begin{lemma}\label{lem:tails}
On the stopped interval,
\begin{align}
 &\int |Y|^2\dv+\sup_t\|J(t)\|_2^2+\int D(J)\dt\lesssim M^2,\label{eq:y}\\
 &-4\int_{\B}ZG\dl=W+o(W),\qquad
 \|G\|_{L^2(d\mu)}\lesssim S\sqrt W,\quad \|J\|_{L^2(d\mu)}\lesssim SM .
 \label{eq:tails}
\end{align}
The error in the work is exponentially small relative to $W$, even
if either factor off the band is replaced by a height contraction
before pairing against the line bound $\gamma$.
\end{lemma}
\begin{proof}
\step{1}{the source $Y$ and the energy of $J$}
In $x<S$ the squared $d\lambda$ norms of $\nabla U,G,J$ cost
$C\mathcal K e^{4S}$ by \eqref{eq:kinetic}. For $x>2S$ we have
$\gamma\le C_* e^{-S/2-3(x-2S)/2}$ by \eqref{eq:record}.
On the band use \eqref{eq:trace}. Thus
$\int |Y|^2\dv=\int\Gamma^2|\nabla U|^2\dl\lesssim M^2$.
Testing the divergence equation by $J$ gives \eqref{eq:y}, since
$\|J(0)\|_2^2\le C\mathcal K=o(M^2)$.

\step{2}{weighted norms and the work}
For $f=G,J$ put $m_f=\sqrt W,M$, respectively. Averaging a starting
point in $[S-1,S]$ and using $f_x=-rf_r$ gives
\begin{equation}\label{eq:anchor}
 \int \sup_{S\le x\le y}|f|^2\dd z\dt
 \lesssim (1+y-S)m_f^2 \qquad (y\ge S).
\end{equation}
Integrate this bound up to $4S$ and sum on unit strips thereafter using
$\beta\le e^{-2(x-4S)}$. For the work use
$\gamma\|J(r,t)\|_{2,z}\|G(r,t)\|_{2,z}$ on each exterior line and
sum using the two tail estimates.
\end{proof}

\subsection{The transport commutator}
Consider first $u^r=a(t)r$, $V=-2a(t)z$. Two particles separated
vertically at the same radius have $r^2\delta z$ constant.
Thus a vertical average transported by this flow has width proportional
to $r^{-2}$. This determines the filter before we estimate any errors.
On each height line let $P_h$ be convolution with the centered Gaussian
$k_h$ of variance $h^2$, and $Q_h=-h\partial_h P_h$.
Its symbol is $(h\xi)^2e^{-(h\xi)^2/2}$, so $0\le Q_h\le1$.
For operators $\mathsf S_1,\mathsf S_2$ write
$[\mathsf S_1,\mathsf S_2]=\mathsf S_1\mathsf S_2-\mathsf S_2\mathsf S_1$.
For $h=c/\rho$, \eqref{eq:kin} gives
\begin{equation}\label{eq:comm}
 [B,P_h]f=-rU_rQ_h f-2(1-\beta)UQ_h f
       +r[U,P_h]f_r+R_h(V)f,\quad
 R_h(v)=[v\partial_z,P_h]-v'Q_h .
\end{equation}
Indeed $rU\partial_rh=-2\beta Uh$, so the width derivative gives
$2\beta UQ_h$ in the radial commutator. The axial part contributes
$V_zQ_h+R_h(V)$. By incompressibility their common coefficient is
$2\beta U+V_z=-rU_r-2(1-\beta)U$. For the affine flow above only the
regularization error survives, exponentially small on $\B$.

The next lemma estimates the two remaining terms, the commutator with a
multiplier and the remainder $R_h$, when they act on a derivative.
\begin{lemma}\label{lem:primitive}
If $j=-f'$ on a height line, then
\begin{equation}\label{eq:primitive}
 \|[u,P_h]j\|_2\lesssim\|f\|_\infty\|u'\|_2,\qquad
 \int_0^\infty |\ip{j}{R_h(v)j}|\frac{dh}{h}
 \lesssim\|f\|_\infty\|j\|_2\|v''\|_2 .
\end{equation}
\end{lemma}
\begin{proof}
Write $\M$ for the height maximal operator on absolute values.
In the first bound integrate the derivative off $f(y)$ and use
$|u(z)-u(y)|\le 2|z-y|\M u'(y)$ and the uniform $L^1$ bounds of
$k_h$ and $d k_h'(d)$.
For $d=z-y$, the kernel of $R_h$ is
\[
 k_h'(d)\{v(z)-v(y)-dv'(z)\}+k_h(d)\{v'(y)-v'(z)\}.
\]
Its derivatives $\partial_z^i\partial_y^j$, $i,j\in\{0,1\}$,
are bounded by
\[
 Ch^{-i-j}(1+|d|/h)^{-4}
 \left(|v''(z)|+|v''(y)|+\int_0^1|v''(z-\theta d)|\dd\theta\right).
\]
Indeed the mixed derivatives of the braces are $v''(z)$ and zero.
Expand both inputs as $P_h j-(f-P_h f)'$ and move derivatives to the
kernel. Separate the products by their endpoint squares. At either
fixed endpoint integration in the other variable of the last bound
with $i=j=0$ costs $Ch\M(v'')$ there. In the segment term the
substitution $d\mapsto\theta d$ preserves the mass bound uniformly.
Thus the pairing costs $Ch\int\M(v'')a_h^2\dd z$, where
\[
 a_h=|P_hj|+|f-P_h f|/h
 \lesssim \min(\M j,\|f\|_\infty/h).
\]
Use $\int_0^\infty\min(a,b/h)^2\dd h=2ab$ and the $L^2$ maximal
inequality. Smooth approximation gives the stated bounds.
\end{proof}

\subsection{Integration in the smoothing width}
All smoothed energy estimates in this paper come from one integration by
parts identity, which we now record. It is the energy identity for an
equation $\LL f=\text{(source)}$, tested with a smoothed copy of $f$ whose
smoothing width depends on the radius.

Let $\Af$ be a linear combination or integral of the filters $P_{c/\rho}$
with coefficients independent of position. Write $\DA$ for the same
combination of $Q_{c/\rho}$. At fixed input, $\Af_r=2r\DA/\rho$.
Use $(\cdot,\cdot)$ for the space-time pairing in $dV$ and a subscript
$z$ for the height pairing. Integration by parts gives
\begin{align}
 &\tfrac12[(f,\Af f)_m]_0^{t_*}+(\nabla f,\Af\nabla f)
 +\int\ip{f}{\Af f}_{z,r=0}\dt+2\int f\DA f\dn \notag\\
 &\hspace{12mm}=\tfrac12(f,[B,\Af]f)-2(f_r,(r/\rho)\DA f)
       +(\LL f,\Af f). \label{eq:identity}
\end{align}
The commutator uses skew symmetry of $B$. Integrating
$-2\int f_r \Af f\dd r\dd z\dt$ gives the axis trace and the last
positive form when $\DA\ge0$.

The four terms on the left of \eqref{eq:identity} are the storage at the
final time, the smoothed dissipation, a trace on the axis, and a positive
form produced by the radial dependence of the width. The right side contains
the transport commutator \eqref{eq:comm}, a radial cross term and the
source.

We now apply the identity to $J$ with the widths $e^{-s}/\rho$, integrated
over $0\le s\le16S$. The positive form then controls $J$ in the measure
$d\mu$, which on the band is comparable to the logarithmic measure
$d\lambda$.
\begin{proposition}\label{prop:J}
For $X=\|J\|_{L^2(d\mu)}$ one has
\begin{equation}\label{eq:X}
 X\lesssim \sqrt S M,\qquad
 \|Z\|_{L^2(\B,d\lambda)}\lesssim \varepsilon^2 S\sqrt W .
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{choice of the filter}
Apply \eqref{eq:identity} to $J$ with
$\Af=\int_0^{16S}P_{e^{-s}/\rho}\dd s$.
Since $\partial_sP_{e^{-s}/\rho}=Q_{e^{-s}/\rho}$, we get
$\DA=P_{e^{-16S}/\rho}-P_{1/\rho}$, which lies between zero and the identity.
The entrance, radial cross term and divergence source cost $O(SM^2)$
by \eqref{eq:y}--\eqref{eq:tails} and
$\|\nabla(\Af J)\|_{L^2(dV)}\le16S\|\nabla J\|_{L^2(dV)}+2X$,
using initially $X\lesssim SM$.

\step{2}{the four commutator terms}
We detail the four terms in \eqref{eq:comm}. For the first, integration
by parts with $\Gamma_z=-r^2J$ gives
\[
 \int r^4 J^4\dv=3\int r^2\Gamma J^2 J_z\dv,\qquad
 \|rJ\|_{L^4(dV)}^2\le3g\|J_z\|_{L^2(dV)} .
\]
Pair $U_r/r$ with $rJ,r\DA J$ in $L^2,L^4,L^4$. The cost is
$CM_0\sqrt W M=o(SM^2)$ since $M\ge S^{-3/4}\sqrt W$.
For the second term, at each width the absolute pairing against $f$
is at most
\begin{equation}\label{eq:reg}
 C e^{-4S}\|f\|_{L^2(d\mu)}
 \|U\|_{L^2_t L^\infty}\sup_t\|f(t)\|_2 .
\end{equation}
This follows from $(1-\beta)dV=e^{-8S}d\mu$ and is exponentially
small relative to $m_f^2$, also for Lipschitz truncations of $G$ vanishing
at zero. Indeed $\|U\|_{L^2_tL^\infty}\le CT^{1/4}\sqrt W$
by the fourth power estimate in Lemma~\ref{lem:record}, and
$T^{1/4}\le e^{S/400}$.

For the third term move the skew commutator to $J$ and use
\eqref{eq:primitive} with $f=F$. The cost per width is bounded by
$C\|J_r\|_{L^2(dV)}\|\gamma U_z\|_{L^2(d\lambda)}\lesssim M^2$
by the proof of \eqref{eq:y}. For the last term sum all widths first
by \eqref{eq:primitive}. The bound becomes
\[
 C\int\gamma\|J\|_{2,z}\|V_{zz}\|_{2,z}\dd x\dt,\qquad
 V_{zz}=-2U_z-rU_{rz}.
\]
On $\B$ this costs $C SM^2+C\varepsilon SM\sqrt W$ by
\eqref{eq:anchor}, \eqref{eq:trace} and \eqref{eq:square}. On $x<S$
use \eqref{eq:kinetic} for $J,U_z$ and \eqref{eq:square} for
$rU_{rz}$, at cost $C_*(\mathcal K e^{4S}+\sqrt{\mathcal K}e^{2S}\sqrt W)$. Above $2S$ sum
unit strips with the decaying $\gamma$. This proves
$\int J\DA J\dn\lesssim SM^2$.

\step{3}{from the positive form to $X$}
The positive form controls $J$ except for the very high and the low axial
frequencies, where $\DA$ is not close to the identity.
For the high frequency deficit use $1-e^{-v}\le v$. Its cost is bounded
by $Ce^{-32S}\sup\rho^{-3}\int J_z^2\dv\lesssim e^{-8S}M^2$.
On $x\ge S$ the low frequencies cost at most
$C\int_{x\ge S}\rho F^2\dv\le C e^{-2S}\mathcal K$ since $J=-F_z$.
On $x<S$ use the exterior estimate. This proves \eqref{eq:X}
since $\beta\ge1/2$ on $\B$.
\end{proof}

Combining the size of the work on the band with the bound for $Z$ gives the
short criterion. It requires the band supremum of the circulation to be
below a small multiple of $1/S$.
\begin{corollary}\label{cor:one}
There is an absolute $c_2>0$ such that
$\liminf_{S\to\infty} S m(S)<c_2$ implies continuation.
In particular every $H_\alpha$ with $\alpha>1$ suffices.
\end{corollary}
\begin{proof}
The work equals $W$ up to a small error, but by Cauchy--Schwarz it is at most
$4\|Z\|\,\|G\|$ on the band, and both norms are controlled by
Lemma~\ref{lem:tails} and Proposition~\ref{prop:J}.
Choose a sequence with $m(S)\le c_2/S$ and set
$\varepsilon=\max(m(S),S^{-5/4})$. By \eqref{eq:tails} and \eqref{eq:X},
\[
 W+o(W)\le4\|Z\|_{L^2(\B,d\lambda)}\|G\|_{L^2(\B,d\lambda)}
       \le C\varepsilon^2 S^2 W .
\]
This is impossible for small $c_2$. Under $H_\alpha$ with $\alpha>1$ one has
$Sm(S)\to0$.
\end{proof}

The short criterion pairs $Z$ and $G$ by Cauchy--Schwarz and uses
only the crude band bound for $G$. To reach the power $3/4$,
Sections~\ref{sec:clip}--\ref{sec:close} follow how the work changes when $G$
is truncated at a level $e^s$ and smoothed in the axial direction at widths
tied to the radius.

\section{How the work changes with amplitude}\label{sec:clip}
The short proof estimated the final size of the work all at once.
Now we start with $G$ truncated at a low level and raise the
level until the entire work is recovered. We have to estimate how much
a newly admitted range of amplitudes adds to the work, and how much of
the radial strain at a given level comes from still larger amplitudes.
The order of truncation and averaging will be different in the two
estimates.

For the rest of the band proof fix a single $S$ in the range of
Section~\ref{sec:prefix}. Suppose continuation fails and assume
\[
 L=\log S,\qquad A=\max(1,S^{3/4}m(S))\le L,\quad
 \varepsilon=A S^{-3/4},\quad M=\varepsilon\sqrt{SW}.
\]
The case $A>L$ already gives the desired lower bound on $m(S)$.
Write $\err(S^{-a})$ for a quantity of modulus at most $C_* L^C S^{-a}$.
The power of $L$ is numerical. In particular,
\begin{equation}\label{eq:smallZ}
 \|Z\|_{L^2(\B,d\lambda)}\le C A^2 S^{-1/2}\sqrt W,\qquad
 \int |G|^{10/3}\dv\lesssim W^{5/3}.
\end{equation}
The first estimate is \eqref{eq:X} with $\varepsilon=AS^{-3/4}$. The second
estimate follows from the three-dimensional Sobolev inequality and
interpolation in time.

The proof uses several numerical choices. Table~\ref{tab:param} lists what each
of them has to achieve. The choices are linked. We have not optimized them. The reader may want to return to the table when a
parameter first appears.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lp{0.66\textwidth}@{}}
\toprule
Choice & Reason\\
\midrule
$W=e^{5S}$ & With $\mathcal K\le e^{S/100}$, an exponent above $4.01$ suffices for $x<S$,
and one below $6$ makes $\Gamma$ small for $x>2S$ (Section~\ref{sec:prefix}).\\
$\rho=r^2+e^{-8S}$ & The filter width $1/\rho$ stays finite on the axis. On the band
$\rho$ differs from $r^2$ by a factor $1+O(e^{-4S})$.\\
$b_-=30L$, $b_+=90L$, $l=60L$ & The three numbers $e^{-b_-}$, $e^{-(b_+-b_-)/2}$ and
$e^{b_+-2l}$ all equal $S^{-30}$, which beats the powers of $S$ that occur.\\
$0\le s\le10S$ & Amplitudes of $G$ above $e^{10S}$ are negligible by \eqref{eq:smallZ}.\\
$d=\sqrt S$, $\delta=d/S$ & Radii are separated by the factor $e^d$. The error $e^{-d}$
beats every power of $S$, while the resulting shift $\delta$ of the levels tends to zero.\\
$1\le k\le7$, $s=kS$ & At $k=1$ the smoothed work is negligible. On $13/2\le k\le7$
it recovers the full work up to a uniform $o(1)$ after normalization.\\
$q=L/100$ & Large $q$ makes $A^2q^{-3/2}$ small. The loss $e^{-6q}=S^{-3/50}$ must still
be larger than the errors, which are of size $S^{-1/4}$ up to powers of $L$.\\
\bottomrule
\end{tabular}
\caption{The numerical choices in the proof of Theorem~\ref{th:main}, with $L=\log S$.}
\label{tab:param}
\end{table}

\subsection{Positive radial forms}\label{sec:forms}
There are two choices to make. First, the amplitude $K$ of a
truncation enters a transport error multiplied by the width $h$.
Taking $Kh=e^{-b}/\rho$ removes the amplitude from that product.
Second, integration by parts in $b$ must leave a positive term at the
first width and a positive integral over all widths. The exponential
weight below splits these two contributions as in \eqref{eq:radial}.
For $0\le s\le10S$ put
\[
 K=e^s,\qquad h=h_b(s,r)=e^{-s-b}/\rho,\qquad
 b_-=30L,\quad b_+=90L,\qquad
 \av{a}=\int_{b_-}^{b_+}e^{-(b-b_-)/2}a(b)\dd b .
\]
The bar has mass $2(1-S^{-30})$. Only the powers $e^{-b_-}=S^{-30}$
and $e^{-(b_+-b_-)/2}=S^{-30}$ matter here. Differentiation in $b$ at fixed
input sends $P_h$ to $Q_h$. In \eqref{eq:identity} take $\Af=P_h$ and
move the radial cross term to the left. Write $\ell_0=\log r$,
$p(b)=\ip{f}{Q_h f}_z$. The cross term in $d\ell_0\dt$ equals
$\beta(\partial_{\ell_0}p-2\beta\partial_b p)$. Since
$\partial_{\ell_0}\beta=2\beta(1-\beta)$, both radial terms together give
\begin{equation}\label{eq:radial}
 2\int \beta^2(p-\partial_b p)\dd x\dt,\qquad
 \av{p-\partial_b p}=p(b_-)+\tfrac12\av p-S^{-30}p(b_+).
\end{equation}
The boundary term vanishes by regularization at the axis and decay at
infinity. The upper endpoint costs at most
$S^{-30}\|f\|_{L^2(d\mu)}^2$.

We record a uniform bound used below. Suppose the outside factor $a$
satisfies $|a|\le CK$, $\|a\|_{2,z}\le C\|G\|_{2,z}$ on each line.
For $H=G$ or a uniformly Lipschitz function of $G$ vanishing at zero,
\begin{equation}\label{eq:caperr}
 |(a,[B,P_h]H)|\le C e^{-b} S^{3/2}W+C_* e^{-S}W .
\end{equation}
In the first term of \eqref{eq:comm} use
$\|Q_h H\|_{2,z}\lesssim h\|H_z\|_{2,z}$,
$Kr h\le e^{-b}/r$ and \eqref{eq:square}. For the second term
use \eqref{eq:reg} with the two line bounds. In the third move the
commutator to $a$ and use $|[U,P_h]a|\lesssim Kh\M U_z$.
The kernel of $R_h(V)$ in Lemma~\ref{lem:primitive} is bounded by
$Ch k_{2h}(z-y)\M(V_{zz})(z)$ by integration along the segment.
Use $Kh=e^{-b}/\rho$ and
\[
 \|U_z\|_{L^2(d\mu)}+\|V_{zz}\|_{L^2(d\mu)}
 \lesssim\sqrt{SW}.
\]
This last bound follows from \eqref{eq:trace} up to $4S$, the tail of
$\beta$, \eqref{eq:kinetic} on $x<S$, and
$\|rU_{rz}\|_{L^2(d\lambda)}\lesssim\sqrt W$.

\subsection{Two orders of truncation}
We now introduce the truncation of $G$ at height $K=e^s$, and the two ways of
combining it with axial smoothing.
Fix a smooth odd function $\Tr$ equal to the identity on $[-1,1]$ and
constant on $[2,\infty)$, with $0\le \Tr'\le1$ and $\Tr''\le0$ on the
positive half-line. The sans-serif $\Tr$ always means this function, and $T$ is the final time.
Set
\[
 \Tr_K(v)=K\Tr(v/K),\qquad f(v)=\Tr(v)-v\Tr'(v),\qquad
 f_K(v)=K f(v/K)=\partial_s \Tr_K(v).
\]
Then $f_K$ is odd and increasing, zero for $|v|\le K$, with
$f_K'$ supported on $K\le|v|\le2K$.
For later use define
\begin{align}
 \psi_s^{(1)}&=\av{P_h f_K(G)},&
 \psi_s^{(2)}&=\av{P_h f_K(P_hG)},\label{eq:twoorders}\\
 u_b&=P_hG,\qquad
 p_f(b)=\int h^2 f_K'(u_b)|\partial_z u_b|^2\dd z,\notag\\
 \PP&=\int_0^{10S}\av{\left(
 \int f_K'(u_b)|P_h\nabla G|^2\dv+
 \int\beta^2 p_f(b)\dd x\dt\right)}\dd s .\label{eq:P}
\end{align}
The derivative inside $P_h\nabla G$ acts on $G$ alone.

Both tests are needed. The first gives the change in the smoothed
truncation as $K$ rises with $h$ held fixed. It is exactly the term
needed when we differentiate the work in Section~\ref{sec:close}.
For the second, the truncation sees $P_hG$. We can therefore measure
how much of the smoothed field exceeds the cutoff. The outer $P_h$
appears on differentiating a convex functional of $P_hG$. Its
dissipation, summed over levels, is $\PP$.
\begin{lemma}\label{lem:two}
With the notation above,
\begin{equation}\label{eq:two}
 \int_0^{10S}\left|\int_{\B}Z\psi_s^{(1)}\dl\right|\dd s
 \le W\err(S^{-1/4}),\qquad \PP\le W\err(S^{-1}).
\end{equation}
\end{lemma}
\idea The function $Z$ is small in $L^2(\B,d\lambda)$ by
\eqref{eq:smallZ}. A translation estimate in $x$ (Step~1) bounds the pairing
of $Z$ with either test by the mean-square $x$-derivative $R$ of the test.
Step~2 bounds $R$ for the first test by applying \eqref{eq:identity} to the
truncated function. Step~3 applies the same idea to a convex functional of the
smoothed function. It bounds $\PP$ by the pairing of $Z$ with the second
test, and $R$ by $\PP$, which closes by Step~1.

\begin{proof}
\step{1}{a translation estimate}
Moving the test from $x$ to $x+l$ increases the averaging length
by a factor close to $e^{2l}$. Choose $l=60L$ so that
$e^{b_+-2l}=S^{-30}$. Put $\B^+=\{S\le x\le2S+l\}$. For either test let
$R=\int_0^{10S}\int_{\B^+}|\partial_x\psi_s|^2\dl\dd s$.
Then
\begin{equation}\label{eq:trans}
 \int_0^{10S}\left|\int_{\B} Z\psi_s\dl\right|\dd s
 \lesssim \|Z\|_{L^2(\B,d\lambda)}
 (L^3 R+S^{-28}W)^{1/2}+S^{-28}W .
\end{equation}
Indeed write $d_s=\psi_s(x)-\psi_s(x+l)$, keeping $z,t$ fixed.
In the square of $\int|d_s|\dd s$, levels within $30L$ of each
other contribute at most $C L l^2 R$ after integration by Cauchy--Schwarz
and translation. For $s'<s-30L$, $\int |d_{s'}|\dd s'\le CK S^{-30}$.
Also
\[
 \int_{\B}\int_0^{10S} K|d_s|\dd s\dl\lesssim S^2W .
\]
For this bound use height $L^1$ contraction, $|f_K(v)|\le
CK\ind_{\{|v|\ge K\}}$, and $|P_h G|\lesssim\M G$ for the second
test. The integral in $s$ is bounded by a constant times the squared
input, controlled on $\B^+$ by \eqref{eq:anchor} and the maximal
theorem. This proves the claimed cost of the separated levels.
For the translated integral move the derivative of $\Gamma^2$ to
the outer Gaussian at $x+l$. Its cost uses
\[
 \frac{1}{r(x)^2 h_b(s,r(x+l))}
   =K e^b(e^{-2l}+e^{2x-8S})\le 2K S^{-30}.
\]
The preceding $L^1$ calculation now bounds the translated work and
proves \eqref{eq:trans}.

\step{2}{truncate first}
Apply \eqref{eq:identity} and \eqref{eq:radial} to $H=f_K(G)$, then
integrate in $s$. The initial term is at most $CS\mathcal K$, since
$|f_K(v)|\le C|v|$. The commutator is
controlled by \eqref{eq:caperr}. The chain term costs $CW$ because
$K|f_K''|\lesssim\ind_{\{K\le |G|\le2K\}}$ has bounded integral
in $s$ at fixed $G$. In the source use $|P_h H|\le CK$ and
$\int K|f_K'(G)|\dd s\lesssim |G|$. Dropping the other positive terms
gives
\[
 \int_0^{10S}\int\beta^2\av{\ip{H}{Q_hH}_z}\dd x\dt\dd s
 \lesssim W+\int |ZG|\dl\le C_* L^C S^{1/2} W .
\]
Here and below the small upper endpoint in \eqref{eq:radial} is
included in the error. The input part of $\partial_x\psi_s^{(1)}$
costs $CW$ in squared norm by bounded overlap. The width derivative
is $-2\beta Q_h$ on fixed input and $Q_h^2\le Q_h$. This bounds
$R$ by the same right side. Apply \eqref{eq:smallZ} and
\eqref{eq:trans} for the first conclusion.

\step{3}{smooth first}
Take $\Phi_K'=f_K$, $\Phi_K(0)=0$ and
$\F=\int\Phi_K(P_hG)\dd z$. Its input derivative is
$P_h f_K(u_b)$. At frozen input $\F_b=p_f$ by integration in height,
and $\F_{\ell_0}=2\beta p_f$. Test the $G$ equation by this input
derivative. The diffusion term from differentiating the input is
$\int f_K'(u_b)|P_h\nabla G|^2\dv$. The remaining radial term is
\[
 \int(-\F_{\ell_0\ell_0}+2\F_{\ell_0})\dd\ell_0\dt
 =4\int\beta^2(p_f-\partial_b p_f)\dd x\dt .
\]
Indeed the radial cross term is the total derivative of
$\F_{\ell_0}$ minus its frozen derivative. The term $-2\partial_r/r$
in $-\Delta_5$ gives the nonnegative axis trace of $2\F$ and
$2\F_{\ell_0}$. The endpoint in time is nonnegative. Since
$0\le\Phi_K(v)\le Cv^2$, integration over all levels costs at most
$CS\mathcal K$ at the initial time.
In transport the error is $(f_K(u_b),[B,P_h]G)$ in absolute value.
Use \eqref{eq:caperr}, $p_f\lesssim\|G\|_{2,z}^2$,
\eqref{eq:radial} and the tail estimate to conclude
\begin{equation}\label{eq:Ppre}
 \PP\lesssim\int_0^{10S}\left|\int_{\B}Z\psi_s^{(2)}\dl\right|\dd s
       + S^{-20}W .
\end{equation}

We verify $R\lesssim\PP$ for this test. The input part uses
$(f_K')^2\lesssim f_K'$. For the explicit width derivative put
$\Psi_b=P_h f_K(P_hG)$. For $b\ge b_-$,
\begin{equation}\label{eq:diffPsi}
 \|\Psi_b-\Psi_{b_-}\|_{2,z}^2
 \lesssim \int_{b_-}^{b}p_f(v)\dd v .
\end{equation}
In fact with $H=h_{b_-}$, $R_0=P_{\sqrt{H^2-h^2}}$, write
$u=P_hG$. Convexity and the Lipschitz bound of $f_K$ give
\[
 \Phi_K(X)-\Phi_K(Y)-f_K(Y)(X-Y)\ge c|f_K(X)-f_K(Y)|^2 .
\]
This follows by integrating the slope difference over a terminal
interval of length proportional to its endpoint size. Average over
Gaussian pairs $X=u(z')$, $Y=R_0u(z)$ with the kernel of $R_0$.
The linear term integrates to zero. Jensen's inequality at $z'$ and
contraction of $P_h$ bound the left side of \eqref{eq:diffPsi} by
$C\int(\Phi_K(u)-\Phi_K(R_0u))\dd z$, as required.
In $\av{\partial_b\Psi_b}$ subtract the constant $\Psi_{b_-}$ before
integrating by parts. Cauchy--Schwarz and \eqref{eq:diffPsi} give a
squared line cost $C\av{p_f}$ since the integral of the weight above
$v$ is bounded by twice its value at $v$. The endpoint weight
$S^{-30}$ also obeys this bound. Multiply by $4\beta^2$ to obtain the
claimed bound for $R$. Finally \eqref{eq:trans} and \eqref{eq:Ppre}
give $\PP\lesssim L^3\|Z\|_{L^2(\B,d\lambda)}^2+S^{-18}W$ by Young's
inequality. This proves \eqref{eq:two}.
\end{proof}

\subsection{Removing large amplitudes from the elliptic source}
The radial velocity is produced by $G$ through $\Delta_5U=G_z$. The next
lemma shows that the part of $G$ above a threshold $a(y)$, which may vary with
the radius $y$ at which $G$ enters this equation, splits into a piece whose
axial derivative is controlled by the small dissipation $\PP$, and a
negligible remainder.
\begin{lemma}\label{lem:reconstruct}
On an arbitrary radial subset of $S/2\le\log(1/y)\le2S$, choose a
measurable threshold $y^{-3}\le a(y)\le e^{8S}$. There is a splitting
\begin{equation}\label{eq:reconstruct}
 G-\Tr_a(G)=\Xi_1+\Xi_2,\qquad
 \int|\partial_z \Xi_1|^2\dv\lesssim\PP,\qquad
 \int|\Xi_2|^2\dl\lesssim S^{-50}W
\end{equation}
on this subset, with $y$ the input radius. No derivative of the
threshold in $y$ is required.
\end{lemma}
\idea The function $v-\Tr_a(v)$ is written as a Lipschitz function of a
square function built from the level derivatives $f_K(v)$ over $K\ge a/4$.
Replacing $v$ by the smoothed $P_hG$ inside this square function produces a
quantity whose axial derivative is controlled by the dissipation in
\eqref{eq:P}.

\begin{proof}
\step{1}{a square function of the levels}
For fixed $a$ let $N_a(v)$ be the $L^2(ds)$ norm of $(f_K(v))_+$
minus that of $(f_K(v))_-$ on $K\ge a/4$. It is odd and nondecreasing.
For $v\ge a$,
\[
 N_a(v)^2=c_f v^2-f(2)^2 a^2/32,\qquad
 c_f=\int_0^\infty u f(1/u)^2\dd u>0 .
\]
Use $u=K/v$ and subtract the saturated lower range. The slope on
$v\ge a$ is at least $\sqrt{c_f}$. Hence $v-\Tr_a(v)$ is a uniformly
Lipschitz function of $N_a(v)$, zero on the image of $[-a,a]$.

\step{2}{the smooth piece $\Xi_1$}
Choose one $b\in[b_-,b_-+1]$ whose gradient integral in
\eqref{eq:P}, integrated in $s$, costs $C\PP$ or less.
In the two norms replace $v$ by $P_hG$ and stop at $s=10S$. Applying
the same Lipschitz function defines $\Xi_1$. Differentiation of the
norms in height and $(f_K')^2\lesssim f_K'$ give the first bound.

\step{3}{the remainder $\Xi_2$}
By reverse triangle and $\|G-P_hG\|_{2,z}\lesssim h\|G_z\|_{2,z}$
the error of this replacement uses
$\int_{K\ge a/4} h^2\dd s\lesssim S^{-60}y^2$.
The missing upper tail costs in squared $d\lambda$ norm at most
$Ce^{4S-40S/3}\int|G|^{10/3}\dv\lesssim e^{-S} W$ by
\eqref{eq:smallZ}. This proves the second bound.
\end{proof}

\section{Dependence on the observation radius}\label{sec:transfer}
The strain at one level can be estimated by an integral over \emph{lower}
levels, because only some sources of $G$ can contribute to it.
A source at radius $y$ has the natural amplitude
$y^{-3}$, since vorticity has scaling degree two and we divide by
one more power of length. Two restrictions apply to $y$. To act from farther out, $y$ should exceed the
observation radius $r$. To survive axial averaging it should also
be large compared with the averaging length, of order $e^{-s}/r^2$
up to powers of $S$.

Ignoring small margins for a moment, these two restrictions say
\[
 y\ge\max(r,e^{-s}/r^2)
 \quad\Longrightarrow\quad
 \log(y^{-3})\le\min(3x,3s-6x)\le s .
\]
\noindent\begin{minipage}[c]{0.50\linewidth}
The two lines meet at $x=s/3$. Each amplitude below the peak occurs
at most twice. On the rising part, a unit interval of amplitudes
in the logarithmic variable uses $1/3$ of a unit of $x$. On the
falling part it uses $1/6$. We can thus integrate in the amplitude
level even if the energy fluctuates with that level. Step~4 below
uses precisely this change of variables.
\end{minipage}\hfill
\begin{minipage}[c]{0.48\linewidth}\centering
\begin{tikzpicture}[x=5.3cm,y=.66cm,font=\small]
\draw[->,navy] (0,0)--(1.14,0) node[below] {$x/S$};
\draw[->,navy] (0,0)--(0,5.2);
\draw[navy!50,dashed] (0,4.5)--(.5,4.5)--(.5,0);
\draw[navy!50,dashed] (1,0)--(1,1.5)--(0,1.5);
\draw[teal,line width=1.4pt] (0,3)--(.5,4.5)--(1,1.5);
\fill[teal] (.5,4.5) circle (1.6pt);
\foreach \x/\v in {0/1,.5/{3/2},1/2}
  \draw[navy] (\x,.075)--(\x,-.075) node[below] {$\v$};
\foreach \y/\v in {1.5/{3/2},3/3,4.5/{9/2}}
  \draw[navy] (-.012,\y)--(0,\y) node[left] {$\v$};
\node[teal] at (.21,3.0) {$3x/S$};
\node[teal,right] at (.69,3.94) {$(3s-6x)/S$};
\end{tikzpicture}\par
{\small Upper bound for $\log(y^{-3})/S$ when $s/S=9/2$.}
\end{minipage}\par\smallskip
We now estimate the errors in these two restrictions.

Let $U[g]$ denote the decaying solution of $\Delta_5 U[g]=g_z$.
Put $d=\sqrt S$, $\delta=d/S$, $k=s/S$ and $H_s=\Tr_{e^s}(G)$.
For $1\le k\le 7+5\delta$ define
\begin{equation}\label{eq:Dk}
 D_k=W^{-1}\int|P_{h_{b_-}(kS,y)/\sqrt2}\partial_z H_{kS}|^2\dv
 \le C .
\end{equation}
The Gaussian here is evaluated at the input radius $y$.
At an observation radius $r=e^{-x}$ in $\B$ define the function of
$z,t$ given by
\[
 U^\flat(r)=U[\ind_{\{e^d r<y\le e^{-S/2}\}}\Tr_{y^{-3}}(G)](r).
\]
Only height derivatives of this expression will be used.

The function $U^\flat$ keeps only inputs at radii between $e^dr$ and
$e^{-S/2}$, truncated at the level $y^{-3}$. The next lemma says that
$U^\flat$ itself is small in $L^\infty$ after multiplication by $r^2$, that
$U_z-U^\flat_z$ is small in $L^2$, and that smoothed axial derivatives of $U$
are controlled by the level energies $D_v$.
\begin{lemma}\label{lem:transfer}
Uniformly in the indicated ranges we have
\begin{align}
 &r^2\|U^\flat(r)\|_{\infty,z,t}\lesssim e^{-2d},\qquad
 \|U_z-U^\flat_z\|_{L^2(\B,d\lambda)}^2
       \le C_* L^C\sqrt S\, W, \label{eq:flat}\\
 &\frac{\|P_{h_b(kS,r)/\sqrt2}U_z\|_{L^2(\B,d\lambda)}^2}{SW}
 \le C\int_1^{k+4\delta}D_v\dd v+\err(S^{-1/2})
 \quad(1\le k\le7+\delta,\ b_-\le b\le b_+).
 \label{eq:transfer}
\end{align}
\end{lemma}
\begin{proof}
\step{1}{kernel bounds}
At height frequency $\xi$ the map $g\mapsto U[g]_z$ is the positive
resolvent $\xi^2(-\Delta_{\R^4}+\xi^2)^{-1}$ on transverse radial
functions. With measure $dy/y$ its kernel is bounded by
\begin{equation}\label{eq:kernel}
 C|\xi|^2y^4 \max(r,y)^{-2}e^{-c|\xi||y-r|}.
\end{equation}
Indeed in the heat integral reserve half the exponential for decay
in $|\xi||y-r|$. The remaining time integral is bounded by a constant
times the inverse square of transverse distance. Its spherical average
is $\max(r,y)^{-2}$ by the harmonic mean value property.
On $y\ge2r$ both this bound and its quotient by $y|\xi|$ have
uniformly bounded $L^2(dy/y)$ norms, by the change $u=y|\xi|$.
Cauchy--Schwarz and Plancherel therefore bound the output at fixed $r$
in $L^2(dz\dt)$ by either $C\|g\|_{L^2(d\lambda)}$ or
$C\|g_z\|_{L^2(dV)}$ on any such radial restriction.

\step{2}{near and exterior radii}
For $y>e^{-S/2}$ the first bound and \eqref{eq:kinetic} give squared
cost $CS\mathcal K e^{2S}$ integrated over $\B$. For $y\le e^d r$ the cost
is $C(1+d)W$. To verify the latter, first take $r|\xi|\le1$. The
$L^2(dy/y)$ norm of \eqref{eq:kernel} divided by $y|\xi|$ on
$y\le e^d r$ is bounded by $C\min(1,e^d r|\xi|)$, splitting at $r$
and $2r$. Its square integrates in $dx$ to $O(1+d)$ for each $\xi$.
For $r|\xi|>1$ use positivity to dominate by the full resolvent on
$|\widehat G|$. With $1/r\le|\xi|$ the required cost is bounded by
the squared $L^2(dV)$ norm of $U_{zz}$ for that input. This is at
most $CW$ by \eqref{eq:ell}, since the absolute Fourier input has
the same height derivative norm.

On the remaining radii Lemma~\ref{lem:reconstruct} with threshold
$y^{-3}$ gives squared cost $C S(\PP+S^{-50}W)$ for the truncation.
Together these bounds give the second inequality in \eqref{eq:flat}.
The height integral of the absolute height derivative of the
five-dimensional Newton kernel at $y>2r$ is at most $C y^{-3}$,
by integrating $C|z|(y^2+z^2)^{-5/2}$. The volume factor is
$y^3\dd y$. Integration of the truncated amplitude $Cy^{-3}$ from
$e^d r$ upward proves the first inequality.

\step{3}{a level chosen at each radius}
For \eqref{eq:transfer} retain the original $G$ on
$e^d r<y\le e^{-S/2}$. Also discard $y<e^{-s+2x-d}$.
For $2r<y<a$ the divided kernel has norm at most $Ca|\xi|$.
The output Gaussian thus makes this deletion cost at most
$C e^{b_+-d}\sqrt W$ in line norm. On the remaining set,
\[
 \log(1/y)\le\min(x-d,s-2x+d),\qquad
 s'=3\min(x,s-2x)+4d .
\]
When the set is nonempty we have $S\le s'\le6S+4d$,
$s'\le s+4d$, and $e^{s'}y^3\ge e^d$. The second bound uses
$\min(x,s-2x)\le s/3$. Lemma~\ref{lem:reconstruct} with $a=e^{s'}$
replaces the input by $H_{s'}$ at squared line cost
$C(\PP+S^{-50}W)$. Smooth this input by the filter in \eqref{eq:Dk}
at level $s'/S$. Its width divided by $y$ is $O(e^{-d})$.
The resulting unweighted $L^2(d\lambda)$ error on the restricted
input is $O(e^{-d}\sqrt W)$, by the height derivative of $H_{s'}$.
Apply the derivative version of the kernel bound to the smoothed
input. Its squared line contribution is at most $CW D_{s'/S}$.

\step{4}{integration along the two slopes}
Finally, as $x$ varies at fixed $s$, the map $x\mapsto s'$ has slopes
$3$ and $-6$. Integration with $dx/S$ costs at most
$(1/3+1/6)\int_1^{k+4\delta}D_v\dd v$. This proves
\eqref{eq:transfer} without any monotonicity assertion about $D_v$.
\end{proof}

\section{Closing the circulation estimate}\label{sec:close}
There are two ways for the smoothed truncation to change when we
raise $s$. The cutoff admits larger values of $G$, and the filter admits
shorter axial wavelengths. Lemma~\ref{lem:two} bounds the first change.
To estimate the second we use the positivity of $Q_h$ on both sides
of the pairing with $Z$.

The reason for the exponential weight is the elementary identity,
for $p\ge0$ and $\theta(k)=e^{-q(k-1)}$,
\[
 \int_1^7\theta(k)\int_1^k p(v)\dd v\dd k
 =\frac1q\int_1^7\bigl(\theta(v)-\theta(7)\bigr)p(v)\dd v .
\]
We will use it twice, first on the strain estimate from
Section~\ref{sec:transfer} and then on the change of the work.

At $s=kS$ write $H=H_s$, $h=h_b(s,r)$, $h_-=h_{b_-}(s,r)$, and define
\begin{align*}
 I_k&=-4W^{-1}\int_\B Z\,\av{P_h H}\dl,&
 g_k&=W^{-1}\int_\B H\,\av{Q_h H}\dl,\\
 j_k&=M^{-2}\int_\B JQ_{h_-}J\dl,&
 z_k&=W^{-1}\int_\B Z\,\av{Q_h Z}\dl .
\end{align*}
All but $I_k$ are nonnegative. Set $q=L/100$, $\theta(k)=e^{-q(k-1)}$.
Denote the integrals of $|I_k|,g_k,D_k,z_k$ against $\theta(k)\dd k$
on $[1,7]$ by $\I,\Q,\D,\Z$, respectively. For $\J$ integrate $j_k$
up to $7+\delta$. The slight extensions prevent losses in shifts of
the height filter.

\para{How the estimates fit together}
Read $\I$ as work, $\D+\Q$ as dissipation of $G$ at the selected
levels, and $\J$ as the corresponding quantity for $J$.
If we temporarily omit error terms, the next two lemmas give
\[
 \D+\Q\lesssim\I,\qquad
 \J\lesssim q^{-1}\D,\qquad
 \I\lesssim A^2q^{-1}\sqrt{\Q\J}
       \lesssim A^2 q^{-3/2}\I .
\]
Thus the first integration in the level is used under a square root.
The second is used on the work itself. The point of keeping the
errors explicit is to decide how large we may take $q$.
\begin{lemma}\label{lem:couple}
One has
\begin{equation}\label{eq:couple}
 \D+\Q\le C\I+\err(S^{-1/2}),\qquad
 \J\le Cq^{-1}\D+\err(S^{-1/4}).
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{the truncated $G$ equation}
Use \eqref{eq:identity} with $P_h,H$. To handle
$-\Tr_K''(G)|\nabla G|^2$ add the integrated equation for the convex
function $C_K(G)$ defined by $C_K(0)=C_K'(0)=0$,
$C_K''=2K|\Tr_K''|$. Its chain term absorbs the preceding term because
$|P_h H|\le2K$. Its trace and terminal storage are nonnegative and
$0\le C_K(v)\lesssim v^2$.
The coefficient multiplying the source in excess of $P_h H$ satisfies
\[
 |(\Tr_K'(G)-1)P_h H+C_K'(G)|\lesssim K\ind_{\{|G|\ge K\}} .
\]
After $dk=ds/S$ integration its band cost divided by $W$ is bounded
by $C\|Z\|_{L^2(\B,d\lambda)}\|G\|_{L^2(\B,d\lambda)}/(SW)
=\err(S^{-1/2})$. Outside use Lemma~\ref{lem:tails}.
The initial term is at most $C\mathcal K$ at every level. Apply
\eqref{eq:caperr} and average \eqref{eq:radial}. On $\B$ the latter
controls $Wg_k$ up to an absolute factor. The averaged gradient
controls $W D_k$ since $P_h=P_{h/\sqrt2}^2$ and the widths decrease
as $b$ increases. This proves the first inequality.

\step{2}{the $J$ equation}
Apply the same width average in \eqref{eq:identity} to $J$.
The lower endpoint in \eqref{eq:radial} controls $M^2 j_k$ on $\B$.
In the divergence source, pair $Y$ with $P_h\nabla J$ and absorb
half the gradient form. The remaining cost is
$C\int|P_{h/\sqrt2}Y|^2\dv$. The term from differentiating the
width will be estimated separately. The exterior and deep parts of
this cost are exponentially small relative to $M^2$ by the proof of
\eqref{eq:y}. On $\B$ the $U_r$ component costs $C\varepsilon^2 W$
by \eqref{eq:square}.

For the other component commute $P_{h/\sqrt2}$ past $\Gamma$.
Replace $U_z$ by $U^\flat_z$ in the commutator. The error has squared
$d\lambda$ norm at most $C_*L^C\varepsilon^2\sqrt S W$
by \eqref{eq:flat}. On each height line \eqref{eq:primitive} gives
\[
 \|[P_{h/\sqrt2},\Gamma]U^\flat_z\|_{2,z}
 \lesssim \|U^\flat\|_{\infty,z}r^2\|J\|_{2,z}.
\]
The squared cost is $O(e^{-4d} X^2)$. For the resulting term
$\Gamma P_{h/\sqrt2}U_z$ use \eqref{eq:transfer}. Dividing by
$M^2=\varepsilon^2 SW$, its main contribution is bounded by
\begin{equation}\label{eq:fubini}
 C\int_1^{7+\delta}\theta(k)\int_1^{k+4\delta}D_v\dd v\dd k
 \le C e^{4q\delta}q^{-1}\D+O(\delta).
\end{equation}
To see this, interchange the two integrations and bound the integral of
$\theta$ from $v-4\delta$ upward by $e^{4q\delta}\theta(v)/q$.
The portion $v>7$ costs $O(\delta)$ by \eqref{eq:Dk}.

\step{3}{the terms without a gradient to absorb}
In $r[U,P_h]J_r$ move the commutator to $J$. On $\B$ the part
$U-U^\flat$ costs $C_* L^C M\varepsilon S^{1/4}\sqrt W$
by \eqref{eq:primitive} with $F$ and \eqref{eq:flat}. For $U^\flat$
use the $L^\infty$ bound directly, giving $CM e^{-2d}X$.
Only height commutation is used. Outside $\B$ use the tail estimate
for $\gamma U_z$ as in Proposition~\ref{prop:J}.

For fixed $b$, $\int_1^{7+\delta}\theta Q_h\dd k$ has height
$L^2$ and $L^4$ operator norms at most $C/S$ by
$Q_h=S^{-1}\partial_k P_h$ and integration by parts. Thus the
explicit width derivative in the divergence term costs $CM X/S$,
and the $rU_r$ commutator costs $C_*\sqrt W M/S$ by the fourth
power calculation in Proposition~\ref{prop:J}. Integrate the
$R_h(V)$ pairing in $ds/S$ with \eqref{eq:primitive}. On $\B$ it
costs $C\varepsilon X\sqrt{SW}/S$, by $V_{zz}=-2U_z-rU_{rz}$.
The exterior and deep parts have the same exponentially small
bounds as before. The regularization, entrance and upper endpoint
errors use \eqref{eq:reg}, \eqref{eq:y} and \eqref{eq:tails}.
After division by $M^2$ these errors and the preceding commutator
costs are $\err(S^{-1/4})$. Together with \eqref{eq:fubini} this
proves the second inequality.
\end{proof}

\subsection{Recovery of the signed work}
The second lemma closes the loop. The energy of $Z=\Gamma J$ is controlled by
the energy of $J$, with the small factor $\varepsilon^2$ from the circulation.
The work $\I$ is controlled by the energies of $H$ and $Z$, because its
derivative in the level $s$ is a pairing of these two positive forms, up to
the error controlled by Lemma~\ref{lem:two}.
\begin{lemma}\label{lem:Z}
One has
\begin{equation}\label{eq:Z}
 \Z\le C\frac{\varepsilon^2 M^2}{W}(\J+S^{-1}),\qquad
 \I\le \err(S^{-1/4})+\frac{C A^2}{q}\sqrt{\Q(\J+S^{-1})}.
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{the energy of $Z$}
For $1\le u\le7$, integrate $Q_h=S^{-1}\partial_kP_h$ and drop the
lower endpoint. This bounds $\int_1^u z_k\dd k$ by the width average of
$(SW)^{-1}\|P_{h_b(uS,r)/\sqrt2} Z\|_{L^2(\B,d\lambda)}^2$.
Put $H'=h_{b_-}((u+\delta)S,r)/\sqrt2$ and replace $\Gamma^2$ in
$Z=-\partial_z(\Gamma^2)/(2r^2)$ by $(P_{H'}\Gamma)^2$.
Since $\Gamma_z=-r^2 J$, translation of $\Gamma$ in height followed
by differentiation of the outer Gaussian costs at most
$C\varepsilon S^{60}e^{-\sqrt S}X$ in norm. The remaining norm is
bounded by $C\varepsilon\|P_{H'}J\|_{L^2(\B,d\lambda)}$.
Recover its square by integration of $Q_{h_-}$ from $1$ to
$u+\delta$. At the lower endpoint the squared cost for $J$ is at most
\[
 CS^{60}e^{2S}\int_\B\rho^2F^2\dl
 \le CS^{60}e^{2S}\int_\B r^2F^2\dv\le CS^{60}\mathcal K ,
\]
since $J=-F_z$ and $\rho\le2r^2$ on the band. This is negligible
relative to $M^2$. It follows that
\[
 \int_1^u z_k\dd k\le
 \frac{C\varepsilon^2M^2}{W}
 \left(\int_1^{u+\delta} j_v\dd v+S^{-1}\right).
\]
Integrate against $-\theta'(u)\dd u$ and the atom of mass $\theta(7)$
at $7$. The shift costs at most $e^{q\delta}$, proving the first bound.

\step{2}{the work}
At $k=1$ move the height derivative in $Z$ to the outer Gaussian.
Use $|H_S|\le2e^S$ and $h^{-1}\le S^{90}e^S\rho$ to obtain
\[
 |I_1|\le CS^{90} e^{2S}W^{-1}\int_\B\Gamma^2\dl
 \le CS^{90}\mathcal K/W .
\]
The band matters here, since $\int_\B\Gamma^2\dl=\int_\B r^2F^2\dv
\le Ce^{-2S}\mathcal K$. Differentiate $I_k$ in $s=kS$. The part from
$\partial_s H_s=f_K(G)$ has integrated absolute cost
$\err(S^{-1/4})$ by Lemma~\ref{lem:two}. For the other part use
Cauchy--Schwarz for the positive form $Q_h$ and the width average.
Thus
\[
 |I_k|\le\err(S^{-1/4})+4S\int_1^k\sqrt{g_v z_v}\dd v,\qquad
 \I\le\err(S^{-1/4})+4S q^{-1}\sqrt{\Q\Z}.
\]
The identity $S\varepsilon M/\sqrt W=A^2$ proves the result.
\end{proof}

\subsection{One band at a time}
\begin{proposition}\label{prop:quant}
If continuation fails, then for an absolute $c>0$
\[
 m(S)\ge c(\log S/S)^{3/4}
 \qquad\text{whenever }S\ge\max\{S_0(M_0),100\log\mathcal K\}.
\]
The quantities $M_0$ and $\mathcal K$ are those of \eqref{eq:Kdata}.
\end{proposition}
\begin{proof}
\step{1}{the integrated work is small}
Suppose instead $m(S)<c(\log S/S)^{3/4}$. Then
$A\le\max(1,cL^{3/4})\le L$. Let $\mathcal E=C_*L^C S^{-1/4}$
dominate the errors in Lemmas~\ref{lem:couple} and~\ref{lem:Z}, including
$S^{-1}$. We put a factor $q$ in front of the error so that the two
energy estimates have the same right side. More precisely,
\[
 \Upsilon=\I+(1+q)\mathcal E,\qquad
 \Q+\D\le C\Upsilon,\qquad q(\J+S^{-1})\le C\Upsilon .
\]
Indeed the first inequality follows from \eqref{eq:couple}, and its
second inequality gives $q\J\le C\D+q\mathcal E$. Thus \eqref{eq:Z} gives
\[
 \I\le\mathcal E+\frac{CA^2}{q^{3/2}}\Upsilon .
\]
The coefficient of $\Upsilon$ is at most $1/2$ for small absolute $c$
and large $S$, since $q=L/100$. Hence
$\I\le(3+q)\mathcal E=\err(S^{-1/4})$.

\step{2}{the top levels recover the full work}
We need a fixed interval where the averaging length is much
smaller than $r$ and the cutoff is high enough to recover the work.
Take, for example, $13/2\le k\le7$. Indeed
\begin{align*}
 \int_\B |G-H_s|^2\dl
 &\lesssim e^{4S-4kS/3}W^{5/3},\\
 \|H_s-P_h H_s\|_{L^2(\B,d\lambda)}
 &\lesssim e^{(6-k)S}\sqrt W .
\end{align*}
The first bound uses \eqref{eq:smallZ}, the second uses
$\sup_\B h/r\le e^{(6-k)S}$ and the height derivative of $H_s$.
After squaring and dividing by $W=e^{5S}$, the exponents of $e^S$
are $4+10/3-4k/3$ and $2(6-k)$, both negative for $k>6$.
Hence $I_k=2(1-S^{-30})+o(1)$ uniformly by \eqref{eq:tails}, the
factor being the mass of our width average. Since $\theta\ge\theta(7)=e^{-6q}$
on $[13/2,7]$, this implies $\I\gtrsim e^{-6q}=S^{-3/50}$. This contradicts
$\I=\err(S^{-1/4})$ from Step~1.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For fixed data $\mathcal K$ is finite by the energy equality.
If continuation fails, Proposition~\ref{prop:quant} applies on every
sufficiently large band. The maximum principle comparison after
\eqref{eq:main} transfers this bound to $b(S)$, a contradiction.
\end{proof}

\begin{remark}\label{rem:boundary}
The two steps of Proposition~\ref{prop:quant} explain the exponent.
Step~1 needs $A^2q^{-3/2}$ small. Step~2 needs the errors in
Lemmas~\ref{lem:couple} and~\ref{lem:Z} to be
smaller than $\theta(7)=e^{-6q}$. These errors are powers of $S$. Hence $q$ can be
at most a multiple of $\log S$, and $A$ at most a small multiple of
$(\log S)^{3/4}$. For $m(S)$ of order $S^{-2/3}$ one would have
$A^2$ of order $S^{1/6}$, beyond our assumption $A\le L$.
Even if the same inequalities extended to this range, the comparison
would require $q$ of order $S^{1/9}$ and errors smaller than $e^{-6q}$.
\end{remark}

\section{How axial velocity reduces circulation}\label{sec:drift}
Circulation vanishes on the axis. Diffusion lowers the maximum of
$|\Gamma|$ on a smaller cylinder whenever the original maximum is positive.
Inward transport can reduce this gain. We quantify the gain using either
a bound for the axial primitive (Theorem~\ref{th:stream}) or a bound for the
dissipation after a vertical translation has been subtracted
(Section~\ref{sec:clock}). The proof is the same except for the transport term, so
we give it once.

In normalized units
$u^r=-\mathcal A_z$ and $V=\mathcal A_r+\mathcal A/r$.
Let $Q_R$ denote the ball of radius $R$ about a point of the axis,
times $(t_0-R^2,t_0]$, with $R^2\le t_0<T$. In coordinates centered at the
spatial tip put $\sigma=(r^2+z^2)^{1/2}$. Define
\[
 D_R^5=R^{-4}\int_{t_0-R^2}^{t_0}\int_{R/4<\sigma<R}
               |\mathcal A|^5\dd r\dd z\dt .
\]
Both $\mathcal A$ and $\Gamma$ have scaling degree zero. We will keep
the flat measure in $D_R$ distinct from $dm$ in energy integrals.

Write $\mathbf b=u^r e_r+Ve_z$ for the meridional drift.
\begin{lemma}\label{lem:contract}
For $f=\Gamma$ and for $f=-\Gamma$, with an absolute $C$,
\begin{equation}\label{eq:decay}
 \sup_{Q_{R/4}} f\le
 \left(1-\exp[-C(1+D_R^2)]\right)\sup_{Q_R} f .
\end{equation}
There is also a local version on $Q_1$. Let $\mathbf b$ be any smooth
axisymmetric divergence-free meridional drift. Let $f$ be smooth on
$\overline{Q_1}$, axisymmetric, zero on the axis, and solve
$(\partial_t+\mathbf b\cdot\nabla-\Delta_3+2r^{-1}\partial_r)f=0$.
If
\begin{equation}\label{eq:drift6}
 \int_{-1}^0\|\mathbf b(t)\|_{L^6(B_1)}^2\dt\le D^2 ,
\end{equation}
then $\sup_{Q_{1/4}}f\le(1-\delta(D))\sup_{Q_1}f$ with $\delta(D)>0$.
\end{lemma}
\idea We follow the Moser method \cite{Moser} for the function
$H=-\gamma_1\log v$, where $v$ measures the distance of $f$ from its
supremum. Because $f$ vanishes on the axis, $H$ is small on a set of positive
measure at early times (Step~1). An energy inequality for $H$ then bounds its
mean and gradient (Step~2), and a Moser iteration bounds $H$ pointwise
(Step~3). We distinguish the two drift estimates only where the
transport term occurs.

\begin{proof}
Rescale to $R=1,t_0=0$. Put $M_f=\sup_{Q_1}f$ and take $d_1=D_1$
in the primitive estimate or $d_1=D$ in \eqref{eq:drift6}. Write
$B=\mathbf b\cdot\nabla$.
Since $f=0$ on the axis, only $M_f>0$ needs proof. For radial cutoffs $\chi(\sigma)$ and a
differentiable function $H$ of $f$, integration by parts with
$r(u^r,V)=(-\partial_z(r\mathcal A),\partial_r(r\mathcal A))$ gives
\begin{equation}\label{eq:adv}
 \left|\int H(f)B\chi\dm\right|
 \le \int |\mathcal A|\,|\chi'|\,|\nabla H(f)|\dm .
\end{equation}

\step{1}{an early set of positive measure}
For $0<\eta<M_f/4$ put
\[
 v=\min\{1,2(1-f/(M_f+\eta))\},\quad
 H=-\gamma_1\log v,\quad Y_1=1-e^{-H},\qquad
 \gamma_1=c/(1+d_1^2)
\]
with $c$ a small numerical constant. Let
$\mathscr L=\partial_t+B-\Delta_3+2r^{-1}\partial_r$.
Since $\mathscr L f=0$, concavity gives $\mathscr L v\ge0$ and
\begin{equation}\label{eq:log}
 \mathscr L H\le-\gamma_1^{-1}|\nabla H|^2,\qquad
 \mathscr L Y_1\le-(\gamma_1^{-1}-1)e^H|\nabla Y_1|^2 .
\end{equation}
Both functions vanish near the axis on the regular cylinder. Concave
smoothing of the minimum justifies these inequalities weakly.

Take $\chi$ nonincreasing, one on $B_{3/4}$ and supported in $B_{7/8}$.
Let $\zeta$ be a nonnegative smooth function of integral one supported
in $(-1,-3/4)$. Test the second inequality by $\zeta\chi^2$.
Integrating the excess radial derivative once gives
\[
 0\le\int \zeta'\chi^2 Y_1\dv+
  2\int\zeta\,\partial_r(\chi^2)Y_1\dd r\dd z\dt
   +C\gamma_1(1+d_1^2).
\]
For the primitive estimate use \eqref{eq:adv}. Diffusion and drift
give at most $2\zeta\chi|\chi'|(1+|\mathcal A|)|\nabla Y_1|$ at the
cutoff. Absorb the gradient by \eqref{eq:log} and use
$\int_{Q_1\cap\{\sigma>1/4\}}|\mathcal A|^2\dv\le C d_1^2$.
Under \eqref{eq:drift6} keep the drift on $Y_1$ and use
\[
 \chi^2|\mathbf b|\,|\nabla Y_1|
 \le(4\gamma_1)^{-1}\chi^2|\nabla Y_1|^2+
          \gamma_1\chi^2|\mathbf b|^2 .
\]
The last integral against $\zeta$ is at most $C\gamma_1d_1^2$.

If $Y_1$ is replaced by one in the displayed inequality for the test,
the first term vanishes and the second is
$-2\int\chi(0,z)^2\dd z\le-3$. Since
$|\partial_r(\chi^2)|\le Cr$, the replacement error is at most
$C\int_{-1}^{-3/4}\int_{B_{7/8}} e^{-H}\dv$.
Choosing $c$ small proves a uniform positive lower bound for this
integral. By Fubini there are absolute $h_0,\epsilon_0>0$ and a set
$\mathscr G\subset(-1,-3/4)$ of measure at least $\epsilon_0$ such that on
each of these slices $H\le h_0$ on a subset of $B_{7/8}$ of
$dm$-measure at least $\epsilon_0$.

\step{2}{control of the mean}
Choose a new decreasing cutoff equal to one through $7/8$ and supported
in $B_1$. For $\mathfrak m(t)=\int H\chi^2\dm$ the first inequality in
\eqref{eq:log} gives
\[
 \mathfrak m'+(2\gamma_1)^{-1}\int\chi^2|\nabla H|^2\dm
 \le g_1(t)=C\gamma_1\left(1+\int_{B_1} P_1^2\dm\right),
 \qquad\int_{-1}^0g_1\dt\le C .
\]
Here $P_1=\ind_{\operatorname{supp}\chi'}|\mathcal A|$ in the
primitive case and $P_1=|\mathbf b|$ in the drift case. These follow
by the same estimates as in Step~1. The radial term has favorable sign.
On each slice of $\mathscr G$ the Poincar\'e
inequality in every $B_s$ with $7/8\le s\le1$ gives
$\int_{B_s}H^2\dm\le C+C\int_{B_s}|\nabla H|^2\dm$ by comparing the
mean with that on the preceding subset. Integrate over the superlevel
balls of $\chi^2$. It follows that
$(\mathfrak m-C_0)_+^2\le C\int\chi^2|\nabla H|^2\dm$ on $\mathscr G$.
Thus $P(t)=\mathfrak m(t)-C_0-\int_{-1}^t g_1$ satisfies
$P'\le-c'\ind_{\mathscr G} P_+^2/\gamma_1$. If $P$ stays positive until
$-3/4$, integrate $(1/P)'$ on this interval. Otherwise monotonicity
suffices. In both cases $\mathfrak m$ stays bounded after $-3/4$. Integrating
the energy inequality again and using Poincar\'e gives
\begin{equation}\label{eq:H}
 \int_{-3/4}^0\int_{B_{7/8}}(H^2+|\nabla H|^2)\dv\le C.
\end{equation}

\step{3}{an iteration with uniform constants}
Put $y=1+H$, $w_k=y^{k/2}$ for $k\ge2$ and write
\[
 E_k(s)=\sup_{-s^2<t\le0}\int_{B_s} w_k^2\dm+
 \int_{Q_s}|\nabla w_k|^2\dv,\qquad I_k(s)=\int_{Q_s} w_k^2\dv.
\]
For $1/4\le s<a<b\le3/4$, test the inequality for $y^k-1$ with
a squared cutoff between $s,a$ and a rising time cutoff.
The subtraction removes the axis value. The two gradient losses are
$k(k-1)y^{k-2}|\nabla H|^2$ and $k\gamma_1^{-1}y^{k-1}|\nabla H|^2$.
The first controls $|\nabla w_k|^2$ and the second absorbs the
diffusion error at the cutoff. Restoring the constant costs at most
$CI_k(a)$.

For the primitive bound use \eqref{eq:adv} and the second gradient
loss once more. This gives
\[
 E_k(s)\le \frac{Ck}{(a-s)^2}
 \left(I_k(a)+\gamma_1\int_{Q_a\cap\{\sigma>1/4\}}|\mathcal A|^2w_k^2\dv\right).
\]
For compactly supported $W_0(r,z)$, including nonzero values at the axis,
\[
 \int r^2 W_0^4\dd r\dd z\lesssim
 \left(\int W_0^2\dm\right)\left(\int|\nabla W_0|^2\dm\right).
\]
Indeed bound $r W_0^2$ both by
$2\int_0^\infty p|W_0\partial_pW_0|\dd p$ at fixed $z$ and by
$2\int_\R r|W_0\partial_z W_0|\dd z$ at fixed $r$. Multiply, integrate
and use Cauchy--Schwarz. Apply this to $w_k$ cut off between $a,b$ and
integrate in time. In flat measure on $Q_a$,
$\|rw_k^2\|_2\lesssim (b-a)^{-1} E_k(b)$ and
$\|rw_k^2\|_1= I_k(a)$. H\"older with $|\mathcal A|^2$ and interpolation in
$L^{5/3}$ now bound the drift term including $\gamma_1$ by
\[
 C I_k(b)^{1/5}(b-a)^{-4/5} E_k(b)^{4/5}
\]
because $\gamma_1 d_1^2\le c$. Choose $a=(s+b)/2$ and use Young's
inequality to obtain
$E_k(s)\le 2^{-16}E_k(b)+Ck^5(b-s)^{-14}I_k(b)$.

Under \eqref{eq:drift6} integrate the transport by parts. The new
cutoff term is at most $C(a-s)^{-1}\int_{Q_a}|\mathbf b|w_k^2\dv$.
By $\|w_k\|_{12/5}^2\le\|w_k\|_2^{3/2}\|w_k\|_6^{1/2}$ on $B_a$ and
H\"older in time with exponents $2,4,4$,
\[
 \int_{Q_a}|\mathbf b|w_k^2\dv
 \le D\Big(\int\|w_k\|_2^6\dt\Big)^{1/4}
       \Big(\int\|w_k\|_6^2\dt\Big)^{1/4}
 \le CD(b-a)^{-1/2}E_k(b)^{3/4}I_k(b)^{1/4}.
\]
For the last step take the supremum of four of the six powers in
the first integral and use Sobolev with a cutoff between $a,b$ in
the second. Young's inequality gives the same estimate for $E_k(s)$
with a constant depending on $D$.

In both cases iterate along $b-(b-s)2^{-j}$. The factor $2^{-16}$
beats $2^{14}$, and the energy is finite for fixed $\eta,k$. Parabolic
Sobolev on $Q_s$ gives, with $C$ numerical in the first case and
depending only on $D$ in the second,
\[
 \|y\|_{L^{5k/3}(Q_s,dV)}
 \le [C k^5(b-s)^{-14}]^{1/k}\|y\|_{L^k(Q_b,dV)} .
\]
Take $k_j=2(5/3)^j$ and decreasing radii $1/4+2^{-j-1}$.
The product is finite since $\sum_j(j+1)/k_j<\infty$.
By \eqref{eq:H}, $H\le C$ on $Q_{1/4}$ independently of $\eta$.
Undo the logarithm and let $\eta\downarrow0$ to obtain
$\sup_{Q_{1/4}} f\le(1-\tfrac12 e^{-C/\gamma_1})M_f$.
This proves \eqref{eq:decay} in the first case and the asserted
contraction with $\delta(D)=\tfrac12\exp(-C(D)/\gamma_1)$ in the second.
\end{proof}

We now iterate Lemma~\ref{lem:contract} over the dyadic radii
$R_j=4^{-j}R_0$. Either hypothesis of Theorem~\ref{th:stream} makes $D_{R_j}$
grow at most like a small multiple of $\sqrt{\log j}$, so the contraction
factors $1-c_*(j+2)^{-\theta_0}$ have a divergent sum of losses.
\begin{proof}[Proof of Theorem~\ref{th:stream}]
\step{1}{the averages $D_{R_j}$}
Choose $R_0<1$ with $R_0^2<T/2$ and set $R_j=4^{-j}R_0$.
For every axis tip at time $T/2\le t_0<T$, either hypothesis gives
\begin{equation}\label{eq:cost}
 D_{R_j}\le C_*+C c_1\sqrt{\log(j+2)} .
\end{equation}
Indeed, under the first bound,
$|\mathcal A(r,z,t)|\le\int_0^1|(ru)V(ru,z,t)|\dd u$
where $u$ here is a scalar integration variable.
Use $\ell(ru)\le\ell(r)+\log(1+|\log u|)$ for $0<u\le1$.
The same estimate with $r/R_j$ as variable and Minkowski in the
flat fifth-power integral give \eqref{eq:cost} for $R_0$ sufficiently
small. Under the time bound use $T-t\ge t_0-t$, take
$u=(t_0-t)/R_j^2$ and note that $\ell(R_j^2)\le\ell(R_j)+\log2$.
Earlier times cost a fixed constant.

\step{2}{iteration}
By \eqref{eq:cost}, $\exp[-C(1+D_{R_j}^2)]\ge c_*(j+2)^{-C'c_1^2}$.
Hence, for small enough $c_1$, the loss in \eqref{eq:decay} is at least
$c_*(j+2)^{-\theta_0}$ with $\theta_0=C'c_1^2<1$, where $c_*>0$ may
depend on the solution. Iterating for both signs on concentric
cylinders gives
$\sup_{r\le R_N,z,T/2\le t<T}|\Gamma|\le
g\exp(-c_*' N^{1-\theta_0})$. The earlier prefix contributes only
$O_*(R_N^2)$. With $S=\log(1/R_N)$, which is comparable to $N$, this bound
decays faster than any power of $S^{-1}$. In particular $Sm(S)\to0$, and
Corollary~\ref{cor:one} gives continuation.
\end{proof}

The same iteration can be combined with Theorem~\ref{th:main} instead of
Corollary~\ref{cor:one}. Then it is enough that the contraction factors are
good on many, not all, of the dyadic radii, and the good radii may depend on
the point.

\begin{corollary}\label{cor:sparse}
With the same $R_j$ and $C$ as in Lemma~\ref{lem:contract}, set
\[
 B_N=\inf_{z_0,\,T/2\le t_0<T}
        \sum_{j=0}^{N-1}\exp[-C(1+D_{R_j}(z_0,t_0)^2)] .
\]
Continuation follows if
$\limsup_{N\to\infty}\{B_N-\tfrac34\log(N/\log N)\}=+\infty$.
\end{corollary}
\begin{proof}
The iteration yields the bound $g e^{-B_N}$ for late times at all
$r\le R_N$. Along a subsequence, $ge^{-B_N}=o((\log N/N)^{3/4})$.
Earlier times contribute $O_*(R_N^2)$. Apply Theorem~\ref{th:main}
at $S=\log(1/R_N)$, which is comparable to $N$.
The infimum is taken after summation, so no common set of good radii
across distinct tips is required.
\end{proof}

\section{The axial velocity on the axis}\label{sec:diff}
This section proves Theorems~\ref{th:two} and~\ref{th:axis} directly from the
vorticity and swirl balances. It uses only Section~\ref{sec:prefix}. The
argument has three parts.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item A weighted radial inequality (Lemma~\ref{lem:moment}) and the elliptic
equation for $U$ show that $-U$ is close to a difference quotient of $V$ on
the axis. The error is controlled by the dissipation of $G$
(Proposition~\ref{prop:diff}).
\item If the solution breaks down, a suitable energy grows at least like
$(T-t)^{-3/2}$. An upper bound for the same energy, obtained through the axis,
then gives a necessary inequality at every late time
(Proposition~\ref{prop:growth}).
\item Both theorems follow by inserting their hypotheses into this
inequality.
\end{enumerate}

\subsection{A weighted radial inequality}
We first allow a general interval length
$r\lambda(r)$. Write $y=r^{-3}$, $y_0=R^{-3}$ and
$\Lambda(y)=\lambda(y^{-1/3})$ for $0<r<R$. Suppose $\Lambda>0$ is
locally absolutely continuous and
\begin{equation}\label{eq:weight}
 y\Lambda'(y)\le\eta\Lambda(y)\quad\text{a.e.},\qquad
 0\le\eta<1,\qquad
 |\Gamma|\le m,\qquad \lambda(r)|\Gamma|^2\le B_0
\end{equation}
on the collar, with the derivative condition on $y\ge y_0$.
The bound on the derivative is needed only from above.

The next lemma is a weighted Hardy-type inequality in the radial variable. It
converts the bound $\lambda|\Gamma|^2\le B_0$ into control of a weighted
moment of $w^4$ by the $L^4$ norm of $F=w/r$. The shift $\phi$ is included
because the axial intervals in $C_\lambda$ have radius-dependent length.
\begin{lemma}\label{lem:moment}
On each height line and each time slice one has
\begin{equation}\label{eq:moment}
 \left(\int_0^R \lambda(r)w^4\dd r\right)^2
 \le\frac{2B_0^2}{3(1-\eta)}\int_0^R F^4 r\dd r .
\end{equation}
The inequality also holds with the height in both integrands
replaced by $z+\phi(r)$ for any measurable shift $\phi$.
\end{lemma}
\begin{proof}
\step{1}{the scalar inequality}
At the indicated heights put $h(y)=\Gamma^4$ and
$D_0(y)=\int_{y_0}^y h(v)\Lambda(v)\dd v$.
Since $h\Lambda^2\le B_0^2$ and
$(y/\Lambda)'\ge(1-\eta)/\Lambda$,
\[
 D_0(y)\le \frac{B_0^2 y}{(1-\eta)\Lambda(y)},\qquad
 D_0(Y)^2=2\int_{y_0}^Y D_0 h\Lambda\dd y
 \le\frac{2B_0^2}{1-\eta}\int_{y_0}^Y y h(y)\dd y.
\]
The first bound follows by integrating
$h\Lambda\le B_0^2/\Lambda\le B_0^2(y/\Lambda)'/(1-\eta)$ from $y_0$ to
$y$. The identity is the fundamental theorem of calculus for $D_0^2$, and the
inequality inserts the first bound.

\step{2}{back to the radius}
The substitutions $w^4\dd r=-h\dd y/3$ and
$F^4r\dd r=-yh\dd y/3$ give the result as $Y\to\infty$.
No derivative acts on the height shift.

\step{3}{sharpness of the scalar constant}
The factor $1/(1-\eta)$
is exact for the scalar inequality on the full half-line. Indeed, take
$\Lambda(y)=y^\eta$ and $h(y)=B_0^2 y^{-2\eta}\ind_{[y_0,Y]}$.
The ratio of the two sides of \eqref{eq:moment} tends to one as
$Y/y_0\to\infty$.
\end{proof}

\subsection{Comparison with the axis}
The next proposition measures how far $-U$ is from the axial difference
quotient $C_{\lambda(r)}$, in the weighted norm that appears in the swirl
balance. Only the dissipation of $G$ enters the bound.
\begin{proposition}\label{prop:diff}
Under \eqref{eq:weight} put
\[
 c_\lambda=\frac{m^2+\sqrt{m^4+2B_0^2/(1-\eta)}}{12},
 \qquad p_R=\int_{r<R}F^4\dm .
\]
At every regular time
\begin{equation}\label{eq:axiserror}
 \int_{r<R} r^2 F^4\,|-U-C_{\lambda(r)}|\dm
      \le c_\lambda\|G_z\|_2\sqrt{p_R}.
\end{equation}
If only $|\Gamma|\le m$ is assumed, the estimate holds for $\lambda\equiv0$,
with $C_0=\tfrac12\partial_zV(0,\cdot)$ and $c_0=m^2/6$.
\end{proposition}
\begin{proof}
Write $U_0(z)=U(0,z)$. By \eqref{eq:kin}, $V_z(0,z)=-2U_0(z)$, so
$C_0=-U_0$. We estimate the radial difference $U-U_0$ and the axial difference
$U_0+C_{\lambda(r)}$ separately, and then bound both together.

\step{1}{radial difference}
At fixed height set $H(\bar r)=\int_{\bar r}^R r^3F^4\dd r$. Since
$r^3F^4=\Gamma^4r^{-5}$, we have $H(\bar r)\le m^4/(4\bar r^4)$. Integration by
parts gives
\[
 \int_0^R \bar rH(\bar r)^2\dd\bar r
 =\int_0^R\bar r^5F(\bar r,z)^4H(\bar r)\dd\bar r
 \le\tfrac14m^4\int_0^R\bar rF(\bar r,z)^4\dd\bar r .
\]
There are no boundary terms, because $H$ is bounded on a smooth slice and
$H(R)=0$. Now integrate $|U(r,z)-U_0(z)|\le\int_0^r|U_r(\bar r,z)|\dd\bar r$
against $r^3F^4\dd r$. By Fubini and Cauchy--Schwarz the result is at most
\[
 \int_0^R|U_r|H\dd\bar r\le
 \Bigl(\int_0^R\Bigl|\frac{U_r}{\bar r}\Bigr|^2\bar r\dd\bar r\Bigr)^{1/2}
 \Bigl(\int_0^R\bar rH^2\dd\bar r\Bigr)^{1/2}.
\]
Integrating in $z$ we obtain
\begin{equation}\label{eq:radialpart}
 \int_{r<R}r^2F^4|U-U_0|\dm\le\tfrac12m^2N_r\sqrt{p_R},\qquad
 N_r=\|U_r/r\|_2 .
\end{equation}

\step{2}{axial difference}
Put $g=U_0'$, $g_\pm=(\pm g)_+$ and $l_*=r\lambda(r)$. The centered difference
quotient in $C_{\lambda(r)}$ is minus the average of $U_0$ over $[z-l,z+l]$.
Hence $-C_{\lambda(r)}$ is the largest such average over $0\le l\le l_*$.
Since $l=0$ is allowed, it is at least $U_0(z)$. For fixed $l$,
\[
 \frac1{2l}\int_{z-l}^{z+l}U_0-U_0(z)
 =\frac12\int_0^l\Bigl(1-\frac sl\Bigr)[g(z+s)-g(z-s)]\dd s .
\]
Keeping the favorable sign on each half and enlarging both kernels to $l=l_*$
gives
\begin{equation}\label{eq:signed}
 0\le-C_{\lambda(r)}-U_0(z)\le\frac12\int_0^{l_*}
 \Bigl(1-\frac s{l_*}\Bigr)[g_+(z+s)+g_-(z-s)]\dd s .
\end{equation}
Substitute $s=\vartheta l_*$ with $0\le\vartheta\le1$, multiply by $r^2F^4\dm$,
and shift the height by $\pm\vartheta l_*$ at fixed $r$ and $\vartheta$. The
radial weight becomes $\lambda w^4\dd r$. By the shifted form of
\eqref{eq:moment} and Cauchy--Schwarz in $z$,
\[
 \int_{r<R}r^2F^4|U_0+C_{\lambda(r)}|\dm
 \le\frac14\sqrt{\frac2{3(1-\eta)}}\,B_0\sqrt{p_R}\,
 \bigl(\|g_+\|_{2,z}+\|g_-\|_{2,z}\bigr)
 \le\frac{B_0}{\sqrt{12(1-\eta)}}\,Z_0\sqrt{p_R},
\]
where $Z_0=\|U_z(0,\cdot)\|_{2,z}$. We used
$\int_0^1(1-\vartheta)\dd\vartheta=\tfrac12$ and
$\|g_+\|_{2,z}+\|g_-\|_{2,z}\le\sqrt2\,\|g\|_{2,z}$.

\step{3}{the joint bound}
The two errors use derivatives of the same function. To see what
this saves, use \eqref{eq:square} with $a=3$ and $a=-3$.
Since $L_{-3}U=G_z-6U_r/r$, the difference consists entirely of
the axis term,
\begin{equation}\label{eq:joint}
 \Bigl\|6\frac{U_r}r-G_z\Bigr\|_2^2+6Z_0^2=\|G_z\|_2^2 .
\end{equation}
Put $P=\|G_z\|_2$. Then $(6N_r-P)^2+6Z_0^2\le P^2$, and by Cauchy--Schwarz, for
$a_1,a_2\ge0$,
\[
 a_1N_r+a_2Z_0\le\tfrac16\Bigl(a_1+\sqrt{a_1^2+6a_2^2}\Bigr)P .
\]
Take $a_1=m^2/2$ and $a_2=B_0/\sqrt{12(1-\eta)}$ to obtain
\eqref{eq:axiserror}. For $\lambda\equiv0$ the axial difference vanishes. Taking $a_2=0$
gives $c_0=m^2/6$.
\end{proof}

\subsection{Growth of the energy at a singular time}
We now combine the $L^4$ balance of $F$ with the $L^2$ balance of $G$. At a singular time the difference quotients $C_\lambda$ must account
for a definite amount of growth in the resulting energy.
\begin{proposition}\label{prop:growth}
In a collar $0<r<R$, $t_0\le t<T$, assume \eqref{eq:weight}, or $|\Gamma|\le m$
and $\lambda\equiv0$, with $0<c_\lambda\le\tfrac12$. Suppose that in the collar
\[
 C_{\lambda(r)}\le\frac{q_0}{r^2}+\frac{a(t)}r+b(t),\qquad
 q_0\ge0,\quad q_0+c_\lambda\le\tfrac12 ,
\]
where $a,b\ge0$ and $a^2+b$ is integrable on $[t_0,t]$ for every $t<T$. Put
\[
 \ell(t)=\log\frac{T-t_0}{T-t},\qquad
 d=\tfrac12+\sqrt{1-2(q_0+c_\lambda)} .
\]
If continuation fails, then for all $t_0\le t<T$
\begin{equation}\label{eq:necessary}
 \int_{t_0}^t\Bigl(\frac{2a^2}{d^2}+4b\Bigr)\dd s\ \ge\ \ell(t)-C_* .
\end{equation}
\end{proposition}
The function $b$ has the scaling of $(T-t)^{-1}$ and $a$ that of
$(T-t)^{-1/2}$, so both terms on the left are critical and typically grow like
$\ell(t)$. The proposition says that they must do so with a definite
coefficient, \emph{at every late time}. To prove continuation it is therefore
enough to violate \eqref{eq:necessary} along one sequence of times.

\idea A lower and an upper bound for the same energy are compared. The lower
bound is Leray's argument \cite{Leray} for the growth of a norm at a singular
time. In the upper bound, the term $a/r$ is absorbed exactly by keeping the
radial derivative of $F^2$ inside a completed square.

\begin{proof}
Write $c=c_\lambda$, $v=F^2$, $p=\int v^2\dm$, $d_0=\int r^2v^2\dm$ and
\[
 \mathcal Y=1+\tfrac16d_0+\tfrac c2\|G\|_2^2 .
\]

\step{1}{two balances}
Multiply $\LL F=-2UF$ by $r^2F^3$. The weight makes $\Delta_5$
symmetric in $r^2dm$, giving the diffusion term
$\tfrac34\int r^2|\nabla v|^2\dm$. As $B(r^2)=2Ur^2$ and the drift
preserves $dm$, transport contributes $-\tfrac12\int Ur^2v^2\dm$
on the left. Multiply the resulting identity by $2/3$.
Testing $\LL G=\partial_z(F^2)$ by $G$ gives the second identity below.
\begin{equation}\label{eq:balances}
 \tfrac16d_0'+\tfrac12\int r^2|\nabla v|^2\dm=-\int Ur^2v^2\dm,\qquad
 \tfrac12(\|G\|_2^2)'+D(G)=-\int G_zv\dm .
\end{equation}
Integration by parts in $r$ gives
\begin{equation}\label{eq:parts}
 \int rvv_r\dm=-p,\qquad \int r^2vv_r\dm=-\tfrac32\int rv^2\dm .
\end{equation}
The first identity and Cauchy--Schwarz yield Hardy's inequality
$\int r^2v_r^2\dm\ge p$. The right side of the second balance is at most
$\sqrt{pD(G)}$, since $\|G_z\|_2^2\le D(G)$.

\step{2}{lower bound for the energy}
Add $c$ times the second balance to the first. Since $c\le\tfrac12$ and
$c\sqrt{pD(G)}\le\tfrac c2(p+D(G))$,
\[
 \mathcal Y'+\tfrac14p+\tfrac c2D(G)\le d_0\|U\|_\infty
 \le Cd_0\|G\|_2^{1/2}D(G)^{1/4}.
\]
The last step is the Fourier splitting in Step~2 of the proof of
Lemma~\ref{lem:record}, combined with \eqref{eq:ell} and \eqref{eq:square}. By
Young's inequality the right side is at most
$\tfrac c4D(G)+C_c(d_0\|G\|_2^{1/2})^{4/3}$, and
$(d_0\|G\|_2^{1/2})^{4/3}\le C_c\mathcal Y^{4/3+1/3}$. Hence
\[
 \mathcal Y'+\tfrac c4D(G)\le C_c\mathcal Y^{5/3}.
\]
If $\mathcal Y$ were bounded, this would bound $\int D(G)\dt$ and therefore
$N$, and Lemma~\ref{lem:record} would give continuation. So $\mathcal Y$ is
unbounded. Integrate $(\mathcal Y^{-2/3})'\ge-\tfrac23C_c$ from $t$ to a sequence
of times on which $\mathcal Y\to\infty$. For every $t_0\le t<T$ this gives
\begin{equation}\label{eq:leray}
 \mathcal Y(t)\ge c'(T-t)^{-3/2}.
\end{equation}

\step{3}{a completed square}
Put $\sigma=\tfrac32-d$. Then $0<\sigma\le1$ and
$\sigma-\sigma^2/2=q_0+c$. Expanding the square and using \eqref{eq:parts},
\begin{equation}\label{eq:square2}
 \tfrac12\int r^2\Bigl(v_r+\frac{\sigma v}r+\frac{av}d\Bigr)^2\dm
 =\tfrac12\int r^2v_r^2\dm-(q_0+c)p-a\int rv^2\dm+\frac{a^2}{2d^2}d_0 .
\end{equation}
In particular
$\tfrac12\int r^2v_r^2\dm+\frac{a^2}{2d^2}d_0\ge(q_0+c)p+a\int rv^2\dm$. For
$a=0$ and $\sigma=1$ this is Hardy's inequality.

\step{4}{upper bound for the energy}
In the first balance write $-U=(-U-C_{\lambda(r)})+C_{\lambda(r)}$ on $r<R$. The
first part contributes at most $c\sqrt{pD(G)}$ by \eqref{eq:axiserror}. The
second contributes at most $q_0p+a\int rv^2\dm+bd_0$ by hypothesis. Together
with $c$ times the second balance, the two mixed terms are at most
$2c\sqrt{pD(G)}\le cp+cD(G)$. Hence
\[
 \mathcal Y'+\tfrac12\int r^2v_r^2\dm
 \le(q_0+c)p+a\int rv^2\dm+bd_0+f,\qquad
 f=\int_{r\ge R}|U|r^2F^4\dm .
\]
By Step~3 and $d_0\le6\mathcal Y$,
\[
 \mathcal Y'\le\Bigl(\frac{3a^2}{d^2}+6b\Bigr)\mathcal Y+f .
\]
The exterior term $f$ is integrable in time by \eqref{eq:kinetic}, since
$r^2F^4=w^2F^2$ and $w,F$ are bounded for $r\ge R$. Divide by $\mathcal Y\ge1$
and integrate to get
\[
 \log\mathcal Y(t)\le\int_{t_0}^t\Bigl(\frac{3a^2}{d^2}+6b\Bigr)\dd s+C_* .
\]
By \eqref{eq:leray} the left side is at least $\tfrac32\ell(t)-C_*$. Multiply by
$\tfrac23$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:two} and necessary increments}
Under $H_\alpha$ the circulation is small near the axis, so the interval
parameter may grow like a power of $x$.
\begin{proof}[Proof of Theorem~\ref{th:two}]
For $x\ge x_0$ use $\lambda=\kappa x^{2\alpha}/A^2$.
In \eqref{eq:weight} one can take
$m=A x_0^{-\alpha}$, $B_0=\kappa$ and $\eta=2\alpha/(3x_0)$
since $x=(\log y)/3$. As $x_0$ increases, $c_\lambda\to\kappa/\sqrt{72}$. By the
strict margin in \eqref{eq:diffcond} we can shrink the collar until
$q_0+c_\lambda\le\tfrac12$. Apply Proposition~\ref{prop:growth} with $a=0$ and
$b=(b_0)_+$. If continuation failed, \eqref{eq:necessary} would give
$4\int_{t_0}^t(b_0)_+\dd s\ge\ell(t)-C_*$ for all late $t$, against the
hypothesis on $b_0$.
\end{proof}

For the constant cap $m=1$ and $\lambda=1$, Proposition~\ref{prop:growth}
permits any $q_0\le\tfrac12-(1+\sqrt3)/12\approx0.272$, without any logarithmic
assumption. Under $H_{2/3}$ take $\kappa=1$, $q_0=0.38$ and $b_0=0$. If
continuation fails, arbitrarily close to the axis and to $T$ there must be
points $(r,z,t)$ such that, simultaneously for every indicated $l$,
\[
 V(0,z+l,t)-V(0,z-l,t)>1.52\,l/r^2,\qquad
 0<l\le r x^{4/3}/A^2 .
\]
Indeed the negation on a late collar gives \eqref{eq:diffcond} with
$b_0=0$.

\subsection{Proof of Theorem~\ref{th:axis}}\label{sec:axis}
The centered difference over an interval of length $2\kappa r$ is at most
$J_q(2\kappa r)^{1-1/q}$. After division by the length it gives a potential
proportional to $r^{-1/q}$, which lies between $r^{-2}$ and $r^0$. Young's
inequality separates the radius from the time dependence.
\begin{proof}[Proof of Theorem~\ref{th:axis}]
We may assume that the integral in
\eqref{eq:axisserrin} is finite when $T$ is replaced by any $t<T$, since
otherwise \eqref{eq:axislower} is trivial.

\step{1}{the case $q=\infty$}
Here $s=1$. Use Proposition~\ref{prop:growth} with $\lambda\equiv0$, so that
$c_0=m^2/6\le\tfrac12$, and with $q_0=a=0$ and
$b=\tfrac12J_\infty(t)$. If continuation fails,
\eqref{eq:necessary} reads
$\int_{t_0}^tJ_\infty\dd t'\ge\tfrac12\ell(t)-C_*$. This includes
$m=\sqrt3$.

\step{2}{the case $1\le q<\infty$}
Let $\lambda\equiv\kappa$ be constant. Then \eqref{eq:weight} holds with
$B_0=\kappa m^2$ and $\eta=0$, and
\[
 c_\lambda=\frac{m^2}{12}\bigl(1+\sqrt{1+2\kappa^2}\bigr).
\]
Since $m<\sqrt3$, we can fix $\kappa>0$ with $c_\lambda<\tfrac12$. Put
$q_0=\tfrac12-c_\lambda>0$. Choosing $l=\kappa r$ in the definition of
$C_\lambda$ gives
\[
 C_\kappa(r,z,t)\le\frac{J_q(t)\,(2\kappa r)^{1-1/q}}{4\kappa r}
 =\mathsf a(t)\,r^{-1/q},\qquad
 \mathsf a(t)=\tfrac12(2\kappa)^{-1/q}J_q(t).
\]
Young's inequality with the exponents $2q$ and $2q/(2q-1)=s$ gives
\[
 \mathsf a\,r^{-1/q}\le\frac{q_0}{r^2}+K_0\,\mathsf a^{\,s},\qquad
 K_0=K_0(q,q_0).
\]
Apply Proposition~\ref{prop:growth} with $a=0$ and $b=K_0\mathsf a^s$. If
continuation fails, then
$4K_0\int_{t_0}^t\mathsf a^s\dd t'\ge\ell(t)-C_*$, which is
\eqref{eq:axislower}.

\step{3}{conclusion}
If the integral in \eqref{eq:axisserrin} is finite, \eqref{eq:axislower} is
violated for $t$ close to $T$. Hence the solution continues.
\end{proof}

\subsection{Explicit constants on short intervals}
The case $q=1$ can be sharpened, because a potential of size $a/r$ is absorbed
exactly in Proposition~\ref{prop:growth}. It also suffices to measure
increases over intervals comparable to the diffusion length. Write
$\tau(t)=\sqrt{T-t}$, take $t_0$ sufficiently late and use one row of the table.
\[
 \begin{array}{lcc}
 \toprule
 \text{Circulation bound on a late collar}&\mathsf L(r)&K\\
 \midrule
 |\Gamma|\le m,\quad 0<m<\sqrt3 &1& K(m)\\[2pt]
 H_\alpha,\quad\alpha>0,\ A>0 &(\log(1/r))^{2\alpha}/A^2&K_*\\
 \bottomrule
 \end{array}
\]
With $h(\sigma)=\sigma-\sigma^2/2$ the constants are
\[
 K(m)^2=\max_{0\le\sigma\le1}\frac{96(\frac32-\sigma)^2}{m^4}\,
 h(\sigma)\bigl(6h(\sigma)-m^2\bigr)_+,\qquad
 K_*^2=\max_{0\le\sigma\le1}576(\tfrac32-\sigma)^2h(\sigma)^2 .
\]
Numerically $K(1)>7.05$ and $K_*>9.09$. For $0<k\le\infty$ let
\[
 M_k(t)=\sup_{0<z_2-z_1\le k\tau(t)\mathsf L(\tau(t))}
 \bigl(V(0,z_2,t)-V(0,z_1,t)\bigr)_+,\qquad
 \Sigma_k^2=\liminf_{t\uparrow T}\frac1{\ell(t)}
 \int_{t_0}^t\Bigl(\frac{M_k(s)}{\mathsf L(\tau(s))}\Bigr)^2\dd s .
\]
Thus $M_\infty$ is the largest increase of $V$ along the whole axis, and
$\Sigma_k$ is a root mean square of $\tau M_k/\mathsf L(\tau)$ in logarithmic
time, along a sequence of end times.
\begin{corollary}\label{cor:axis}
The solution continues if, for some $0<k\le\infty$,
\begin{equation}\label{eq:shortcond}
 \frac{\Sigma_k^2}{K^2}+\frac{2\Sigma_k}k<1,
\end{equation}
where the second term is zero for $k=\infty$. For example, under the cap
$|\Gamma|\le1$ it suffices that
\[
 \limsup_{t\uparrow T}\sqrt{T-t}\;M_{10}(t)<3.65 ,
\]
which involves only axial intervals of length at most $10\sqrt{T-t}$.
\end{corollary}
At unit circulation, a singularity requires the axial velocity on the
axis to increase by about $3.65/\sqrt{T-t}$ over some interval of length at
most $10\sqrt{T-t}$, at times arbitrarily close to $T$. The interval is short, but it may lie anywhere on the
axis. The averaged version controls a mean over the whole time interval
$[t_0,t]$. Small values at isolated times alone do not control that mean.
\begin{proof}
\step{1}{choice of parameters}
Choose $\Sigma>\Sigma_k$ still satisfying \eqref{eq:shortcond}. We claim that there
are $0<\sigma\le1$ and $\kappa>0$ such that $\lambda=\kappa\mathsf L$ gives
$c_\lambda\le h(\sigma)$ on a late collar and
\begin{equation}\label{eq:axischoice}
 \frac{\Sigma^2}{8\kappa^2(\frac32-\sigma)^2}+\frac{2\Sigma}k<1 .
\end{equation}
For a constant cap, $c_\lambda\le h$ means
$\kappa^2\le12h(6h-m^2)/m^4$. Under $H_\alpha$, $c_\lambda\to\kappa/\sqrt{72}$ as
the collar shrinks, so any $\kappa^2<72h^2$ is allowed. Inserting these limits
into $8\kappa^2(\frac32-\sigma)^2$ gives the two maxima above. In
Proposition~\ref{prop:growth} take $q_0=h(\sigma)-c_\lambda$, so that
$d=\frac32-\sigma$.

\step{2}{a bound for $C_\lambda$}
Put $\mathsf B=M_k/\mathsf L(\tau)$ and use the half-length
$l=\min(r\lambda(r),\tfrac12k\tau\mathsf L(\tau))$. Since $2l\le k\tau\mathsf L(\tau)$,
the centered difference is at most $M_k/(4l)$, and
$1/l\le1/(r\lambda(r))+2/(k\tau\mathsf L(\tau))$. We obtain
\begin{equation}\label{eq:axisC}
 C_{\lambda(r)}\le\frac{\mathsf B}{4\kappa r}
 +\Bigl(\frac{\varepsilon(t)}{4\kappa}+\frac1{2k}\Bigr)\frac{\mathsf B}\tau,
 \qquad 0\le\varepsilon(t)\to0 .
\end{equation}
In the first row $\varepsilon=0$. In the second row, for $r\le\tau$ use
$\mathsf L(r)\ge\mathsf L(\tau)$. For $r=y\tau$ with $1\le y\le R/\tau$ the ratio
$\mathsf L(\tau)/\mathsf L(r)$ is at most $(1+\log y/\log(1/R))^{2\alpha}$, and it
tends to one for each fixed $y$ as $\tau\to0$. Hence
$\varepsilon(t)=\sup_{1\le y\le R/\tau}
y^{-1}(\mathsf L(\tau)/\mathsf L(y\tau)-1)\to0$.

\step{3}{conclusion}
Take a sequence $t\uparrow T$ along which
$\int_{t_0}^t\mathsf B^2\dd s\le\Sigma^2\ell(t)$. Since
$\int_{t_0}^t\tau^{-2}\dd s=\ell(t)$, Cauchy--Schwarz gives
$\int_{t_0}^t\mathsf B/\tau\dd s\le\Sigma\ell(t)$ and
$\int_{t_0}^t\varepsilon\mathsf B/\tau\dd s=o(\ell(t))$. If continuation failed,
\eqref{eq:necessary} with the coefficients from \eqref{eq:axisC} would give
\[
 1\le\frac{\Sigma^2}{8\kappa^2d^2}+\frac{2\Sigma}k ,
\]
against \eqref{eq:axischoice}. For the example, $K=K(1)$ and $k=10$, and
\eqref{eq:shortcond} holds for $\Sigma_{10}\le3.65$.
\end{proof}

\subsection{The cost of small circulation}\label{sec:smallcap}
If the circulation is small, the swirl can feed the energy only far from the
axis, and the vorticity at a singularity has to be larger. The circulation below is
measured at the same time as the vorticity. Set
\[
 R(t)=(T-t)^{3/8},\qquad
 \mu(t)=\sup_{0<r<R(t),\ z\in\R}|\Gamma(r,z,t)| ,
\]
in the normalized units of Section~\ref{sec:intro}. The power $3/8$ is chosen so
that the contribution from $r\ge R(t)$ is integrable after division by the
energy. We use the energy of Proposition~\ref{prop:growth} with $c=1/3$,
\[
 \mathcal Y=1+\tfrac16\int r^2F^4\dm+\tfrac16\|G\|_2^2 .
\]

We obtain bounds on axial increments and on the azimuthal vorticity
averaged in time. The bound on $\mathcal Y$ holds at every late time.
\begin{corollary}\label{cor:vort}
Suppose that continuation fails and that $\mu(t)\le1$ for all late $t$. For
$1\le q\le\infty$ and $2/s+1/q=2$ let $J_q$ be as in Theorem~\ref{th:axis}. Put
$B_q=s^{-1}q^{-1/(2q-1)}(2/3)^s$, $B_\infty=2/3$ and $C_3=(36/125)^{1/4}$. Then
\begin{align}
 B_q\int_{t_0}^t(\mu^4 J_q)^s\dd t'&\ \ge\ \tfrac32\,\ell(t)-C_*,
 \label{eq:weightedaxis}\\
 \int_{t_0}^t\bigl(\mu^4\|G\|_2\bigr)^{4/3}\dd t'
 &\ \ge\ \Bigl(\frac{27}{2C_3^2}\Bigr)^{2/3}\ell(t)-C_* . \label{eq:weightedvort}
\end{align}
Moreover, as $t\uparrow T$,
\begin{equation}\label{eq:pointwise}
 \mathcal Y(t)\Bigl(\int_t^T\mu(t')^{16/3}\dd t'\Bigr)^{3/2}\ \ge\
 \frac{15\sqrt5}8-o(1) .
\end{equation}
\end{corollary}
The coefficient in \eqref{eq:weightedvort} is about $8.59$. The self-similar
rate would be $\|\omega^\theta/r\|_2\sim(T-t)^{-3/4}$. By \eqref{eq:weightedvort} a
singularity at circulation $m$ must exceed this rate by a factor of order $m^{-4}$,
on average in logarithmic time. The bound \eqref{eq:pointwise} holds at every late
time. If $\mu\le m$, it reads
\[
 \mathcal Y(t)\ \ge\ (4.19-o(1))\,m^{-8}\,(T-t)^{-3/2} .
\]
Under $H_\alpha$ one has $\mu(t)\le C(\log\frac1{T-t})^{-\alpha}$, and
\eqref{eq:pointwise} gives
$\mathcal Y(t)\ge c\,(\log\frac1{T-t})^{8\alpha}(T-t)^{-3/2}$ at every late time. For
$q=\infty$ and circulation at most one, \eqref{eq:weightedaxis} improves the
constant $\frac12$ in Theorem~\ref{th:axis} to $\frac94$.

\idea In the balance for $\mathcal Y$ the diffusion pays for a radial velocity
of size $1/(4r^2)$. Only the excess over this size has to be estimated, and it
lives at radii larger than about $|U|^{-1/2}$. There the factor $\Gamma^4$ can
be taken out. What remains is a cubic integral along the axis, which is
controlled by the increments of $V$.

\begin{proof}
\step{1}{pay for the excess only}
The lower bound \eqref{eq:leray} holds for $c=1/3$, since it uses only the two
balances \eqref{eq:balances}. Put $g=(-U(0,\cdot))_+$ and $P=\|G_z\|_2$. Add
$\tfrac13$ of the second balance to the first and split
$-U=-U(0,\cdot)+(U(0,\cdot)-U)$ on $r<R(t)$. The radial difference is bounded
by \eqref{eq:axiserror} with $\lambda\equiv0$ and $m=\mu$. Together with the
mixed term of the $G$ balance it costs at most
\[
 \Bigl(\frac{\mu^2}6+\frac13\Bigr)P\sqrt p\ \le\ \tfrac12P\sqrt p\ \le\ \tfrac14(p+P^2) .
\]
Hardy's inequality gives $\frac12\int r^2|\nabla v|^2\dm\ge\frac12p$. Hence
$\frac14p$ is still available. It can be written as
$\int r^2F^4\cdot\frac1{4r^2}\dm$, so it reduces the remaining work to
\[
 \int_{r<R}r^2F^4\Bigl(g-\frac1{4r^2}\Bigr)_+\dm
 +\int_{r\ge R}r^2F^4\Bigl(|U|-\frac1{4r^2}\Bigr)_+\dm .
\]
For $a\ge0$ one has
\[
 \int_0^\infty r^{-5}\Bigl(a-\frac1{4r^2}\Bigr)_+\dd r=\tfrac43a^3,\qquad
 \Bigl(a-\frac1{4r^2}\Bigr)_+\le r^2a^2 .
\]
Since $r^2F^4\dm=\Gamma^4r^{-5}\dd r\dd z$, we use the identity in the first
integral with $a=g$ and the inequality in the second one with $a=|U|$. With
$M_0=\|\Gamma(0)\|_\infty$ this gives
\begin{equation}\label{eq:excess}
 \mathcal Y'+\tfrac1{12}P^2\ \le\ \tfrac43\,\mu^4\int_\R g^3\dd z+e(t),
 \qquad e(t)=M_0^4R(t)^{-4}\|U\|_2^2 .
\end{equation}
The radius $R(t)$ enters only after the time derivative has been taken. Since
$R^{-4}=(T-t)^{-3/2}$, the bounds \eqref{eq:leray} and \eqref{eq:kinetic} give
$\int_{t_0}^Te/\mathcal Y\dt<\infty$.

\step{2}{the cubic integral along the axis}
On the axis $V_z=-2U$, so $V_z=2g$ where $g>0$. Let $I$ be a component of the
set $\{g>h\}$, $h>0$. The increment of $V$ over $I$ is $2\int_Ig\dd z$, hence
$2\int_Ig\dd z\le J_q|I|^{1-1/q}$. Let $n(h)$ be the number of components and
$\Lambda_1(h)$ their total length. Sum over the components with H\"older's
inequality, multiply by $2h$ and integrate in $h$ to obtain
\[
 \int g^3\dd z=\int_0^\infty2h\int_{\{g>h\}}g\dd z\dd h
 \le\tfrac12J_q\Bigl(\int_0^\infty2h\Lambda_1(h)\dd h\Bigr)^{1-1/q}
 \Bigl(\int_0^\infty2h\,n(h)\dd h\Bigr)^{1/q}.
\]
The first bracket equals $\|g\|_{2,z}^2$. Each component has two endpoints, so
by the coarea formula the second bracket equals
$\int g|g'|\dd z\le\|g\|_{2,z}\|g'\|_{2,z}$. Therefore
\begin{equation}\label{eq:cubic}
 \int g^3\dd z\le\tfrac12J_q\,\|g\|_{2,z}^{2-1/q}\,\|g'\|_{2,z}^{1/q}.
\end{equation}

\step{3}{two trace bounds}
The identity \eqref{eq:joint} gives $6\|U_z(0,\cdot)\|_{2,z}^2\le P^2$, so
$\|g'\|_{2,z}\le P/\sqrt6$. The same identity holds for every decaying solution of
$\Delta_5f=h$ in place of $\Delta_5U=G_z$. Apply it with $h=G$ and
$f_z=U$. This is possible on axial frequencies $\delta<|\xi|<1/\delta$, and
one lets $\delta\downarrow0$. The result is
$6\|U(0,\cdot)\|_{2,z}^2\le\|G\|_2^2$. Hence
$\|g\|_{2,z}\le\|G\|_2/\sqrt6\le\sqrt{\mathcal Y}$.

\step{4}{the bound for the increments}
Put $y=P/\sqrt{6\mathcal Y}$, so that
$\|g'\|_{2,z}\le y\sqrt{\mathcal Y}$. Divide
\eqref{eq:excess} by $\mathcal Y$ and insert \eqref{eq:cubic} to get
\[
 (\log\mathcal Y)'\ \le\ \tfrac23\mu^4J_q\,y^{1/q}-\tfrac12y^2+\frac e{\mathcal Y}
 \ \le\ B_q(\mu^4J_q)^s+\frac e{\mathcal Y} .
\]
The last step is the maximum over $y\ge0$. For $q=\infty$ the factor $y^{1/q}$
is one. Integrate in time and use \eqref{eq:leray}. This is
\eqref{eq:weightedaxis}.

\step{5}{a sharp cubic inequality}
For the vorticity we use \eqref{eq:cubic} with $q=2$ in a sharp form. Every
$g\ge0$ in $H^1(\R)$ satisfies
\begin{equation}\label{eq:sharpcubic}
 \int g^3\dd z\le C_3\,\|g\|_{2,z}^{5/2}\,\|g'\|_{2,z}^{1/2},
\end{equation}
with equality for $g(z)=\cosh^{-2}z$. See \cite{DELL} for the full family.
For a direct proof assume $g\ne0$. Let $h=\max g$, $a=\int g^2\dd z$ and
$b=\int(g')^2\dd z$. By Cauchy--Schwarz, and since $g$ runs through $(0,h)$ on both
sides of a maximum,
\[
 b\Bigl(ha-\int g^3\dd z\Bigr)\ge\Bigl(\int g\sqrt{h-g}\,|g'|\dd z\Bigr)^2
 \ge\Bigl(2\int_0^hv\sqrt{h-v}\dd v\Bigr)^2=\frac{64}{225}h^5 .
\]
Hence $\int g^3\dd z\le ha-\frac{64}{225}h^5/b$. The maximum of the right side over
$h>0$ is $C_3a^{5/4}b^{1/4}$.

\step{6}{the bounds for the vorticity and the energy}
Use \eqref{eq:sharpcubic} instead of \eqref{eq:cubic} in Step~4. This replaces
$J_2$ by $2C_3\|g\|_{2,z}$ in the case $q=2$. With
$\|g\|_{2,z}\le\|G\|_2/\sqrt6$ one obtains \eqref{eq:weightedvort}. With
$\|g\|_{2,z}\le\sqrt{\mathcal Y}$ and $B_2\,2^{4/3}=(2/3)^{1/3}$ one obtains
\[
 \mathcal Y'\le(2/3)^{1/3}C_3^{4/3}\mu^{16/3}\,\mathcal Y^{5/3}
 +\frac e{\mathcal Y}\,\mathcal Y .
\]
Therefore $D=\mathcal Y^{-2/3}$ satisfies
\[
 D'+\frac{2e}{3\mathcal Y}D\ \ge\ -(2/3)^{4/3}C_3^{4/3}\mu^{16/3} .
\]
By Step~1 the integral of $e/\mathcal Y$ over $(t,T)$ tends to zero, and
$D(t)\to0$ by \eqref{eq:leray}. Integration from $t$ to $T$ gives
\[
 D(t)\le(1+o(1))\,(2/3)^{4/3}C_3^{4/3}\int_t^T\mu(t')^{16/3}\dd t' .
\]
Since $\frac94C_3^{-2}=\frac{15\sqrt5}8$, this is \eqref{eq:pointwise}.
\end{proof}

\section{Energy and critical norms before a singularity}\label{sec:clock}
The proof uses two consequences of a bound on dissipation at one
scale. Proposition~\ref{prop:quant} says that if the solution becomes
singular, circulation at that scale must stay above a positive
threshold. Lemma~\ref{lem:contract} says that the same bound reduces the
maximum circulation on a smaller cylinder by a definite factor.
Infinitely many such reductions are incompatible with the threshold.

\subsection{The energy loss}
We prove the statements of Theorem~\ref{th:clock} for $\Theta$, first the lower bound
and then the divergence.
\begin{proof}[Proof of \eqref{eq:price} for $\Theta$]
Fix $0\le t<T$ and put $\Theta=\Theta(t)$. Both sides are invariant under scaling and
translation in time. We may therefore assume that $T-t=1$ and move the starting time
to zero. Then $u$ is regular on $[0,1)$, it breaks down at time $1$, and
$\int_0^1\|\nabla u\|_2^2\dd t'=\Theta$.

\step{1}{a starting time with two derivatives}
The band estimate needs only the norm of the second derivatives
at one time. Choose $t_1\in(0,1/2)$ with
$A_1(t_1)\le2\Theta$, where $A_j=\|\nabla^ju\|_{L^2(\R^3)}^2$.
Test by $-\Delta u$ and bound the nonlinear term by
$C\|\nabla u\|_3^3\le C A_1^{3/4} A_2^{3/4}$. Young's inequality gives
\[
 A_1'+A_2\le C A_1^3 .
\]
Comparison with the scalar equation bounds $A_1$ by $C(1+\Theta)$
on a following interval of length $c(1+\Theta)^{-2}$ contained in
$(0,1)$. Integration gives $\int A_2\dt\le C(1+\Theta)$ there.
Thus $A_2(t_2)\le C(1+\Theta)^3$ at some $t_2$ in that interval.

\step{2}{the band estimate}
Restart at $t_2$. Now $\mathcal K\le C(2+\Theta)^3$ by
\eqref{eq:Kdata}, and the maximum principle retains the original
circulation bound. Thus $S=C(M_0)\log(2+\Theta)$, with the constant
large enough, is admissible in Proposition~\ref{prop:quant}.
The band $S\le x\le2S$ lies in $r<1$, hence
$\Gamma_{\max}(t)\ge m(S)\ge c(\log S/S)^{3/4}$. It follows that
$\Gamma_{\max}(t)^{-4/3}\le CS/\log S$ and $\log(e+1/\Gamma_{\max}(t))\le C\log S$.
The product of these two bounds is $\Phi(\Gamma_{\max}(t))\le CS$, which is
\eqref{eq:price} for $\Theta$.
\end{proof}

\begin{proof}[Proof that $\Theta(t)\to\infty$]
Suppose on the contrary that $\Theta(t_j)\le\Theta_1$ along a sequence
$t_j\uparrow T$. Put $\ell_j=\sqrt{T-t_j}$.

\step{1}{one scale}
Fix $j$ and write $\ell=\ell_j$, $\varrho=\ell/2$. We show that, with
$\delta>0$ depending only on $\Theta_1$,
\begin{equation}\label{eq:onescale}
 \sup\{|\Gamma(r,z,t)|:\ r\le\ell/8,\ z\in\R,\ T-\ell^2/16\le t<T\}
 \le(1-\delta)\,\Gamma_{\max}(t_j).
\end{equation}
Choose a height $z_0$ and a time $t_0\in[T-\ell^2/16,T)$. For a height $z$ let
$c(z,t)$ be the mean of $V(\cdot,t)$ over the ball of radius $\varrho$ about the
axis point of height $z$. Solve $\dot Z(t)=c(Z(t),t)$ backwards from
$Z(t_0)=z_0$ on $[t_0-\varrho^2,t_0]$, which is contained in $(t_j,T)$. In the
moving coordinates $y=(x-Z(t)e_z)/\varrho$, $s=(t-t_0)/\varrho^2$ the function
$\Gamma$ solves the equation of Lemma~\ref{lem:contract} with the
divergence-free drift $\varrho(u^re_r+(V-\dot Z)e_z)$. By symmetry the mean of the
meridional velocity over the ball is $c\,e_z$. The Poincar\'e and Sobolev
inequalities on the ball therefore give
\[
 \int_{-1}^0\|\varrho(u^re_r+(V-\dot Z)e_z)\|_{L^6(B_1)}^2\dd s
 \le\frac C\varrho\int_{t_j}^T\|\nabla u\|_{L^2(\R^3)}^2\dt\le2C\Theta_1 .
\]
Apply Lemma~\ref{lem:contract} to $\pm\Gamma$, whose supremum on the cylinder is
at most $\Gamma_{\max}(t_j)$, and evaluate at $s=0$. Since $z_0$ and $t_0$ are
arbitrary, \eqref{eq:onescale} follows.

\step{2}{infinitely many scales}
Pass to a subsequence with $\ell_{j+1}\le\ell_j/8$. By \eqref{eq:onescale},
$\Gamma_{\max}(t_{j+1})\le(1-\delta)\Gamma_{\max}(t_j)$, so
$\Gamma_{\max}(t_j)\to0$. This contradicts the bound
$\log(2+\Theta_1)\ge c\,\Phi(\Gamma_{\max}(t_j))$ from \eqref{eq:price}.
\end{proof}

\subsection{From the dissipation to one instant}
The next lemma bounds the dissipation on a time interval by a Sobolev norm at its
left endpoint. It holds for flows without symmetry. The kinetic energy does not
appear in the bound, because the low frequencies are treated separately.
\begin{lemma}\label{lem:onetime}
Let $u$ be a smooth solution with finite energy on $[t,T)$. For
$\frac12\le s\le1$, with an absolute constant $C$,
\begin{equation}\label{eq:onetime}
 1+\Theta(t)\le C\,\bigl(1+\mathcal N_s(t)\bigr)^{5/(5-2s)}.
\end{equation}
\end{lemma}
\idea Freeze the low frequencies of $u$ at the initial time and estimate the
difference in $L^2$. The initial $L^2$ norm of the difference is controlled by
$\mathcal N_s$. If the frequency threshold is chosen well, the frozen part has a
bounded gradient and changes the energy balance only by a constant factor.
\begin{proof}
Scale and translate so that $t=0$ and $T=1$. Put $B=1+\|u(0)\|_{\dot H^s}^2$ and
choose $R\le1$ with $R^{5-2s}B=1$. Let $v$ be the Fourier projection of $u(0)$ to
$|\xi|\le R$, considered as a field that does not depend on time, and let $w_1=u-v$.
By Plancherel and Cauchy--Schwarz in frequency,
\[
 \|w_1(0)\|_2^2\le R^{-2s}B,\quad
 \|v\|_\infty^2\le CR^{3-2s}B,\quad
 \|\nabla v\|_\infty^2\le CR^{5-2s}B=C,\quad
 \|\nabla v\|_2^2\le R^{2-2s}B\le B .
\]
The equation for $w_1$ is
\[
 \partial_tw_1+u\cdot\nabla w_1+w_1\cdot\nabla v+v\cdot\nabla v+\nabla p
 =\Delta w_1+\Delta v .
\]
Test it with $w_1$. The terms with $u\cdot\nabla w_1$ and $\nabla p$ vanish, since
$u$ and $w_1$ are divergence free. The other terms give
\[
 (\|w_1\|_2^2)'+\|\nabla w_1\|_2^2\le C\|w_1\|_2^2
 +C\bigl(\|\nabla v\|_2^2+\|v\|_\infty^2\|\nabla v\|_2^2\bigr)
 \le C\|w_1\|_2^2+C\bigl(B+R^{5-4s}B^2\bigr).
\]
By the choice of $R$,
\[
 R^{5-4s}B^2=R^{-2s}B\cdot R^{5-2s}B=R^{-2s}B=B^{5/(5-2s)}.
\]
Gronwall's inequality on $[0,1)$ bounds $\sup\|w_1\|_2^2$ and
$\int\|\nabla w_1\|_2^2\dt$ by $CB^{5/(5-2s)}$. Since $\nabla u=\nabla w_1+\nabla v$, the
same bound holds for $\int_0^1\|\nabla u\|_2^2\dt=\Theta(0)$.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{th:clock}]
By \eqref{eq:onetime}, $\mathcal N_s(t)\to\infty$ because $\Theta(t)\to\infty$.
Moreover $\log(2+\Theta(t))\le C\log(2+\mathcal N_s(t))$, so \eqref{eq:price} for
$\Theta$ implies \eqref{eq:price} for $\mathcal N_s$ with a smaller $c$.
\end{proof}

\subsection{Conditions on the initial data}\label{sec:data-examples}
We now use \eqref{eq:price} at the initial time.
\begin{proof}[Proof of Theorem~\ref{th:data}]
Take $C\ge\Phi(1)/\log2$. Then \eqref{eq:data} implies
$\Phi(\|\Gamma(0)\|_\infty)\ge\Phi(1)$, hence $\|\Gamma(0)\|_\infty\le1$, and the
constant $c$ in \eqref{eq:price} is absolute. Suppose that the solution breaks down
at a finite time $T$. Apply \eqref{eq:price} with $t=0$ and $s=\frac12$. Since
$\mathcal N_{1/2}(0)=\|u(0)\|_{\dot H^{1/2}}^2$, $\Gamma_{\max}(0)\le\|\Gamma(0)\|_\infty$
and $\Phi$ is decreasing,
\[
 2\log\bigl(2+\|u(0)\|_{\dot H^{1/2}}\bigr)\ \ge\
 \log\bigl(2+\|u(0)\|_{\dot H^{1/2}}^2\bigr)\ \ge\
 c\,\Phi\bigl(\|\Gamma(0)\|_\infty\bigr).
\]
This contradicts \eqref{eq:data} if $C>2/c$.
\end{proof}

\para{Two families of initial data}
The explicit sufficient conditions on the data in \cite[Remark~1.1]{Wei}
and \cite[Remark~1.3]{Pal} use, up to fixed normalization factors,
\[
 m=\|\Gamma(0)\|_\infty,\qquad
 P_0=(\|J(0)\|_2+\|G(0)\|_2)(1+m)^3\|u(0)\|_2^3 .
\]
For large $P_0$ these conditions require $m=O((\log P_0)^{-p})$
with $p=3/2$ and $5/4$, respectively. Neither data test contains
\eqref{eq:data}, and neither is contained in it. We compare the
displayed sufficient tests at the initial time only.

Take nonzero smooth cutoffs $\phi,\psi$ supported in $(1,2)$ and
$(-1,1)$, respectively. All the fields below are pure swirls,
smooth, compactly supported and divergence free. Thus $G(0)=0$ and
$J(0)=-\partial_z u^\theta(0)/r$.

\emph{A narrowing annulus.} Put $R=e^{-n}$ and
$u^\theta(0)= (nR)^{-1}\phi(r/R)\psi(z)$. Changing variables gives
\[
 m\asymp n^{-1},\quad \|u(0)\|_2\asymp n^{-1},\quad
 \|J(0)\|_2\asymp(nR)^{-1},\quad \|\nabla u(0)\|_2\lesssim(nR)^{-1}.
\]
Then $\log P_0\sim n$, so both earlier bounds fail for large $n$.
Interpolation gives $\|u(0)\|_{\dot H^{1/2}}\lesssim n^{-1}e^{n/2}$.
Thus the logarithm in \eqref{eq:data} is $O(n)$, whereas
$\Phi(m)\asymp n^{4/3}\log n$. Our test applies.

\emph{Radial oscillations.} Put $u^\theta(0)=
a\phi(r)\psi(z)\sin(nr)$ with fixed small $a>0$.
Then $m\asymp a$ and $P_0=O(a^4)$ uniformly in $n$.
Both earlier tests hold for sufficiently small $a$. Indeed in
\cite[Remark~1.3]{Pal} one can take $\varepsilon$ a fixed multiple of $a$.
The available length is of order $a^{-4/5}$, whereas the required logarithm
is at most $O(1+|\log a|)$. On the other hand,
$\|\nabla u(0)\|_2\asymp an$ by averaging $\cos^2(nr)$, and
$\|u(0)\|_{\dot H^2}\lesssim an^2$. Interpolating $\dot H^1$ between
$\dot H^{1/2}$ and $\dot H^2$ gives
$\|u(0)\|_{\dot H^{1/2}}\gtrsim a\sqrt n$.
Hence \eqref{eq:data} fails for large $n$.

If \eqref{eq:data} fails, the bound for $\Theta$ still limits the time at which a
first singularity can appear.
\begin{corollary}\label{cor:when}
There are absolute constants $c,C>0$ such that the first singular time satisfies, in
units with $\nu=1$,
\[
 T\ \le\ C\,\|u(0)\|_{L^2(\R^3)}^4\,
 \exp\bigl(-c\,\Phi(\|\Gamma(0)\|_\infty)\bigr).
\]
\end{corollary}
\begin{proof}
The bound $T\le C\|u(0)\|_2^4$ is due to Leray \cite{Leray}. This proves the claim
if $\|\Gamma(0)\|_\infty$ is not small. If it is small, use \eqref{eq:price} at
$t=0$. Since $\Theta(0)\le\|u(0)\|_2^2/(2\sqrt T)$,
\[
 \frac{\|u(0)\|_2^2}{2\sqrt T}\ \ge\ \exp\bigl(c\,\Phi(\|\Gamma(0)\|_\infty)\bigr)-2
 \ \ge\ \tfrac12\exp\bigl(c\,\Phi(\|\Gamma(0)\|_\infty)\bigr),
\]
and it remains to square.
\end{proof}

The last remark compares the lower bound \eqref{eq:price} with the total energy.
\begin{remark}\label{rem:kappa}
Put $x=\log(1/\sqrt{T-t})$. The energy allows at most
$\Theta(t)\le\|u(0)\|_2^2/(2\sqrt{T-t})$. So under $H_\alpha$ a singularity requires
\[
 c\,x^{4\alpha/3}\log x\ \le\ \log(2+\Theta(t))\ \le\ x+C_*
\]
at every late time. For $\alpha\ge3/4$ this is impossible, in agreement with
Theorem~\ref{th:main}. For $\alpha=2/3$ the left side is of order $x^{8/9}\log x$.
Hence, under $H_{2/3}$, the solution continues if
$\log(2+\min\{\Theta(t),\mathcal N_s(t)\})=o(x^{8/9}\log x)$ along one sequence
$t\uparrow T$.
\end{remark}

\section*{Concluding remarks}
\addcontentsline{toc}{section}{Concluding remarks}
In the terminology of Theorem~\ref{th:main}, a singularity would require
$b(S)\ge c(\log S/S)^{3/4}$ on \emph{every} sufficiently small cylinder.
The role of the exponent is clearest in Section~\ref{sec:close}. The two
integrations in the amplitude level give $q^{-3/2}$, while recovering
the work limits $q$ to logarithmic size. This leaves open whether
$H_{2/3}$ suffices. We also do not know whether a small uniform bound
on the circulation alone suffices, or whether any finite bound suffices.

\section*{Statements}
\addcontentsline{toc}{section}{Statements}
\para{Use of AI tools}
The author used Gemini Carbon for rapid literature exposition, reading/understanding existing recent papers and exploring arguments. It also helped to develop and check calculations throughout the paper. The author takes full responsibility for the content.

\para{Data and code availability}
The proofs are analytical. The accompanying Python script checks selected
constants, exponent identities and scalar examples. The estimates for
solutions of the equations require the arguments in the text.

\para{Competing interests}
The author declares no competing interests.


\begin{thebibliography}{99}
\bibitem{CT} C. Cao and E. S. Titi,
\emph{Global regularity criterion for the 3D Navier--Stokes equations
involving one entry of the velocity gradient tensor},
Arch. Ration. Mech. Anal. \textbf{202} (2011), no.~3, 919--932.
\href{https://doi.org/10.1007/s00205-011-0439-6}{doi:10.1007/s00205-011-0439-6}.
\bibitem{Chang} M.-Y. Chang,
\emph{A maximal trace estimate and Hardy inequality in cylindrical geometry},
preprint, \arx{2612.23606} (2026).
\bibitem{CFZ} H. Chen, D. Fang and T. Zhang,
\emph{Regularity of 3D axisymmetric Navier--Stokes equations},
Discrete Contin. Dyn. Syst. \textbf{37} (2017), no.~4, 1923--1939.
\href{https://doi.org/10.3934/dcds.2017081}{doi:10.3934/dcds.2017081}.
\bibitem{CTZ} H. Chen, T.-P. Tsai and T. Zhang,
\emph{Remarks on local regularity of axisymmetric solutions to the 3D
Navier--Stokes equations}, Comm. Partial Differential Equations \textbf{47}
(2022), no.~8, 1680--1699; Correction, ibid. \textbf{48} (2023), 987--988.
\href{https://doi.org/10.1080/03605302.2023.2215296}{doi:10.1080/03605302.2023.2215296}.
\bibitem{DELL} J. Dolbeault, M. J. Esteban, A. Laptev and M. Loss,
\emph{One-dimensional Gagliardo--Nirenberg--Sobolev inequalities: remarks on
duality and flows}, J. Lond. Math. Soc. (2) \textbf{90} (2014), no.~2, 525--550.
\href{https://doi.org/10.1112/jlms/jdu040}{doi:10.1112/jlms/jdu040}.
\bibitem{FKS} R. Farwig, H. Kozono and H. Sohr,
\emph{Regularity of weak solutions for the Navier--Stokes equations via energy
criteria}, in: Advances in Mathematical Fluid Mechanics, Springer, 2010,
215--227.
\href{https://doi.org/10.1007/978-3-642-04068-9_13}{doi:10.1007/978-3-642-04068-9\_13}.
\bibitem{LZ} Z. Lei and Q. S. Zhang,
\emph{Criticality of the axially symmetric Navier--Stokes equations},
Pacific J. Math. \textbf{289} (2017), no.~1, 169--187.
\href{https://doi.org/10.2140/pjm.2017.289.169}{doi:10.2140/pjm.2017.289.169}.
\bibitem{Leray} J. Leray,
\emph{Sur le mouvement d'un liquide visqueux emplissant l'espace},
Acta Math. \textbf{63} (1934), 193--248.
\bibitem{Liu} Y. Liu,
\emph{Solving the axisymmetric Navier--Stokes equations in critical spaces (I): the
case with small swirl component}, J. Differential Equations \textbf{314} (2022),
287--315. \href{https://doi.org/10.1016/j.jde.2022.01.011}{doi:10.1016/j.jde.2022.01.011}.
\bibitem{Moser} J. Moser,
\emph{A Harnack inequality for parabolic differential equations},
Comm. Pure Appl. Math. \textbf{17} (1964), 101--134.
\bibitem{Pal} S. Palasek,
\emph{A logarithmic regularity criterion for the axisymmetric Navier--Stokes
equations}, preprint, \arx{2610.29012} (2026).
\bibitem{Pan} X. Pan,
\emph{Regularity of solutions to axisymmetric Navier--Stokes equations
with a slightly supercritical condition},
J. Differential Equations \textbf{260} (2016), no.~12, 8485--8529.
\bibitem{Ser2} G. Seregin,
\emph{Necessary conditions of potential blow up for Navier--Stokes equations},
J. Math. Sci. (N.Y.) \textbf{178} (2011), no.~3, 345--352.
\bibitem{Ser} G. Seregin,
\emph{Local regularity of axisymmetric solutions to the Navier--Stokes
equations}, Anal. Math. Phys. \textbf{10} (2020), Paper No.~46.
\href{https://doi.org/10.1007/s13324-020-00392-1}{doi:10.1007/s13324-020-00392-1}.
\bibitem{Wei} D. Wei,
\emph{Regularity criterion to the axially symmetric Navier--Stokes equations},
J. Math. Anal. Appl. \textbf{435} (2016), 402--413.
\href{https://doi.org/10.1016/j.jmaa.2015.09.088}{doi:10.1016/j.jmaa.2015.09.088}.
\bibitem{Zhou} D. Zhou,
\emph{A special Hardy estimate in the axisymmetric swirl problem},
preprint, \arx{2610.31435} (2026).
\bibitem{Compression} R.~Shahmurov, \emph{Critical Compression in Axisymmetric Swirl}, J. Math. Fluid Mech., in press. Preprint version, arXiv:2604.21213.
\bibitem{History} R.~Shahmurov, \emph{Axisymmetric Navier--Stokes with Swirl: Regularity and Blow-Up Constraints}, arXiv:2610.24142 (2026).
\bibitem{Whitney} R.~Shahmurov, \emph{A Whitney-circulation continuation criterion for the axisymmetric Navier--Stokes equations}, working manuscript (December 2026).
\end{thebibliography}
\end{document}